\documentclass[11pt,a4paper]{scrartcl}
\usepackage[british]{babel}
\usepackage{mystyle-koma-enhanced}
\usepackage{needspace}
\definecolor{JGUred}{RGB}{193,0,42}
\definecolor{JGUgrey}{RGB}{99,99,99}
\definecolor{JGUblue}{RGB}{4,99,128}
\declaretheorem[style=mystyleplain,name=Theorem]{maintheorem}

\declaretheorem[style=mystyleplain,name=Corollary,numberwithin=maintheorem]{maincorollary}
\AddToHook{env/maintheorem/before}{\Needspace{5\baselineskip}}
\AddToHook{env/maincorollary/before}{\Needspace{5\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{6\baselineskip}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\setcomp}{^{\mathtt{c}}}
\newcommand{\Jlow}{\underline J}
\MSC{60K35, 82B43}
\Keywords{long-range percolation, finite size criterion, critical percolation, transitive graphs}
\title{A uniform finite-size criterion for independent bond percolation on transitive graphs}
\author{Christian Mönch}
\date{22 December 2026}
\hypersetup{hypertexnames=false,pdflang={en-GB},pdfauthor={Christian Mönch},pdftitle={A uniform finite-size criterion for independent bond percolation on transitive graphs}}
\begin{document}
\maketitle
\begin{abstract}
We combine the recent middle-box comparison of Wu and Yang
(\href{https://arxiv.org/abs/2612.32129}{arXiv:2612.32129}) with the
finite exterior targets and the weighting of contacts from the
mid-ball exploration method for long-range percolation
(\href{https://arxiv.org/abs/2612.17574}{arXiv:2612.17574}). This gives a
finite size criterion for the existence of an infinite cluster, without the need for sprinkling. On a transitive graph of superlinear
growth, a finite set that meets a sufficiently large cluster with high
probability also meets an infinite cluster with high probability at
the same intensity and cutoff. The size threshold is uniform over
summable invariant independent bond laws with a common positive lower
bound on the opening probabilities of a fixed connected invariant
graph of bounded range. It follows that for every summable invariant
connection kernel with connected support there is no infinite cluster
at any finite critical intensity. On \(\Z^d\), \(d\ge2\), the only
symmetries required are translation invariance and bond reversal.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

Consider invariant long-range percolation on a transitive graph \(H\).
Suppose that a fixed ball meets an open cluster of size at least \(n\)
with probability at least \(q>0\). How large must \(n\) be to ensure
that the same ball meets an infinite cluster with probability at
least \(q/2\)? For a fixed law the existence of such a threshold
follows by letting \(n\) tend to infinity. The point of our
\emph{finite size criterion} is that under the hypotheses of
Theorem~\ref{thm:criterion} a single threshold works for all the
bond laws and cutoffs under consideration.

To see why uniformity matters, suppose that percolation occurs at
intensity \(\beta>0\) in the model of Theorem~\ref{thm:critical}.
Choose \(q\) strictly below the probability that the ball meets an
infinite cluster. We may choose \(n\) uniformly for intensities in
\([\beta/2,\beta]\) and all sufficiently large cutoffs. At intensity
\(\beta\) the probability of meeting a cluster of size at least \(n\)
then exceeds \(q\) even at some finite cutoff. Indeed, each occurrence
of this event is witnessed by an open tree on \(n\) vertices meeting
the ball. Once the cutoff is fixed, the event depends on finitely
many bonds, so the strict inequality persists at some intensity
\(\beta'\in(\beta/2,\beta)\). Applying the criterion with the same
\(n\) gives percolation at \(\beta'\), which rules out percolation
at criticality.

An early instance of this continuity argument is the proof of
Barsky, Grimmett and Newman for half-spaces%
~\cite[Proposition~2.1]{bgn}. For long-range percolation on \(\Z^d\)
with power-law decay of exponent \(d<s<2d\), Berger%
~\cite[Theorem~2.6 of the corrected version]{berger} used the
presence of a large cluster inside a cube to show that percolation
persists under a small uniform thinning of the bonds. Duminil-Copin,
Sidoravicius and Tassion~\cite{dst} used a finite connection event
to rule out critical percolation in slabs.

Our earlier finite size criterion~\cite[Proposition~4.1]{midballs}
keeps the cutoff fixed but increases the intensity to join large
components. This \emph{sprinkling} may exceed the decrease in
intensity allowed by continuity. For nearest-neighbour bond
percolation on \(\Z^d\), \(d\ge3\), Wu and Yang%
~\cite[Theorem~1.1]{wuyang} recently obtained a finite size
criterion without sprinkling, uniform in the bond parameter.

The two proofs share an induction on cluster size. Given that a
ball is likely to meet a cluster of size at least \(n\), how much
probability do we lose on increasing the size threshold? Both
arguments use an intermediate ball or box to bound this loss.
They differ in how they choose it and what they require of it.

In the mid-ball method of Diskin, Easo, Ramanan Radhakrishnan,
Sudakov and Tassion~\cite{derst}, connection probabilities determine
the position of the ball along a path. In our adaptation%
~\cite{midballs} the path runs from a neighbour of a possible
finite cluster towards a set of targets in its exterior. We seek
a ball along this path for which two events are each likely.
Inwards, the ball should be connected to the cluster or to one
of its neighbours. Outwards, it should be connected to the target
set, or the components meeting it should together contain
sufficiently many vertices.

Wu and Yang place a third translate of a box halfway between two
others, rounding to the lattice. Condition on the two end boxes
meeting distinct large clusters. Any large cluster meeting the
middle box must differ from at least one of these two. The
difficulty is to show that the middle box is still likely to
meet a large cluster under this conditioning. Wu and Yang%
~\cite[(3.1)]{wuyang} bound the conditional probability of missing
all large clusters by the cube root of the unconditional probability.
This allows one to repeat the comparison at shorter distances
without sprinkling.

We adapt this bisection to compare the cluster of the root with
that of an auxiliary vertex joined to randomly marked sites.
As in~\cite{midballs}, we use a fixed graph of bounded range to
locate the balls but weight contacts with large exterior clusters
along bonds of all retained lengths. We also use the comparison
by colouring of~\cite{midballs} in Section~\ref{sec:shells}.
On \(\Z^2\) there are only \(O(r^2)\) translates of a fixed box
within distance \(r\). Section~\ref{sec:method} explains why this
gives too few boxes for the direct counting argument and how we
overcome the difficulty by constructing long paths with short jumps.

\subsection{The finite size criterion}

Let \(H=(V,E_H)\) be an infinite connected locally finite graph with
root \(o\). Fix a transitive subgroup \(\Gamma\) of its automorphism
group. For a graph \(F\) on \(V\) write \(d_F\) for its graph
distance and \(B_r^F(x)\) for the closed ball of radius \(r\)
about \(x\). In growth estimates \(r\) ranges over positive integers.
We say that \(H\) has \emph{superlinear growth}
if \(\sup_{r\ge1}|B_r^H(o)|/r=\infty\).
A \emph{skeleton} is a connected \(\Gamma\)-invariant graph
\(G=(V,E_G)\) with \(d_H(x,y)\le R_G<\infty\) for every edge
\(\{x,y\}\in E_G\). Its maximum degree \(\Delta\) is finite.

On the unordered pairs of distinct vertices take independent bonds
with symmetric opening probabilities \(p(x,y)\in[0,1]\). Put
\(p(x,x)=0\). For a fixed \(0<p_0<1\) require
\begin{equation}\label{eq:class}
 \begin{split}
 p(gx,gy)&=p(x,y) \quad (g\in\Gamma),\qquad \sum_y p(o,y)<\infty,\\
 p(x,y)&\ge p_0 \quad(\{x,y\}\in E_G).
 \end{split}
\end{equation}
Write \(\PP_p\) for this product law. At cutoff
\(R\in\mathbb N\cup\{\infty\}\) retain only pairs at \(H\)-distance
at most \(R\). Let \(C_{x,R}\) be the resulting open cluster of
\(x\). For a finite nonempty set \(K\), called the \emph{seed}, set
\(M_{K,R}=\max_{x\in K}|C_{x,R}|\). We omit the subscript \(R\)
when \(R=\infty\). We write \(A\leftrightarrow B\) if an open
path joins a vertex of \(A\) to a vertex of \(B\), identifying a
vertex with its singleton.

\begin{maintheorem}[Finite size criterion]\label{thm:criterion}
Suppose \(H\) has superlinear growth. Fix \(H,\Gamma,G,p_0\) as above.
For each finite nonempty \(K\subset V\) and \(0<\delta<1/2\) there is
an integer \(N\ge2\) such that, for every law satisfying~\eqref{eq:class}
and every \(R\ge R_G\),
\begin{equation}\label{eq:criterion}
 \PP_p(M_{K,R}\ge N)\ge 1-\delta
      \quad\Longrightarrow\quad
 \PP_p(M_{K,R}=\infty)>1-2\delta.
\end{equation}
In fact
\begin{equation}\label{eq:uniformtail}
 \lim_{n\to\infty}\ \sup_{p,\ R\ge R_G}
                  \PP_p(n\le |C_{o,R}|<\infty)=0 .
\end{equation}
\end{maintheorem}

To deduce~\eqref{eq:criterion} from~\eqref{eq:uniformtail},
fix \(\varepsilon>0\). By the union bound and transitivity, for
all sufficiently large \(N\) we have
\[
 \PP_p(M_{K,R}\ge N)-\PP_p(M_{K,R}=\infty)
 \le |K|\PP_p(N\le |C_{o,R}|<\infty)<\varepsilon
\]
uniformly over the laws in~\eqref{eq:class} and \(R\ge R_G\).
Take \(\varepsilon=\delta\) for~\eqref{eq:criterion} and
\(\varepsilon=q/2\) for the assertion in the opening paragraph.

The event \(\{M_{K,R}\ge N\}\) is equivalent to the existence of
an open tree on \(N\) vertices meeting \(K\). Thus it increases to
\(\{M_K\ge N\}\) as \(R\to\infty\), and for finite \(R\) it depends
only on bonds in the \(R(N-1)\)-neighbourhood of \(K\) in \(H\).
Each restriction with \(R\ge R_G\) still satisfies~\eqref{eq:class},
so uniformity in \(p\) includes uniformity in the cutoff.

No common upper bound on the row sums in~\eqref{eq:class} is assumed.
Above quadratic growth, Proposition~\ref{prop:fast} gives a procedure
for computing \(N\) from a cubic volume lower bound and the other
data. At quadratic growth our proof gives no numerical threshold.

\subsection{Absence of percolation at criticality}

Let \(J:V^2\to[0,\infty)\) be symmetric, \(\Gamma\)-invariant,
zero on the diagonal and summable, i.e.\ \(\sum_yJ(o,y)<\infty\).
Suppose the pairs with positive rate connect \(V\). At intensity
\(\beta\ge0\) write \(\PP_\beta\) for the product law with
\(p_\beta(x,y)=1-e^{-\beta J(x,y)}\). Define
\[
 \theta_R(\beta)=\PP_\beta(|C_{o,R}|=\infty),\qquad
 \theta(\beta)=\theta_\infty(\beta),\qquad
 \beta_{\mathsf c}=\inf\{\beta\ge0:\theta(\beta)>0\},
\]
with \(\inf\varnothing=\infty\).

In the truncation theorem of~\cite[Theorem~A]{midballs} we can
now replace \(\beta>\beta_{\mathsf c}\) by \(\theta(\beta)>0\).

\begin{maintheorem}\label{thm:critical}
If \(H\) has superlinear growth, then for every finite \(\beta>0\),
\[
 \theta(\beta)>0\quad\Longrightarrow\quad
 \theta_R(\beta')>0\ \text{for some }R<\infty
                         \text{ and }0<\beta'<\beta.
\]
In particular \(\theta(\beta_{\mathsf c})=0\) whenever
\(\beta_{\mathsf c}<\infty\).
\end{maintheorem}

\begin{proof}[Proof of Theorem~\ref{thm:critical} given Theorem~\ref{thm:criterion}]
Suppose \(\theta(\beta)>0\) for some finite \(\beta>0\). Construct
the skeleton as in~\cite[\S3]{midballs}. Choose a finite path of
positive rates from \(o\) to each neighbour in \(H\) and take all
\(\Gamma\)-translates of their edges. By transitivity this connects
\(V\), and the rates on these edges have a positive lower bound
\(\Jlow\). For \(t\in[\beta/2,\beta]\), the laws satisfy~\eqref{eq:class}
with \(p_0=1-e^{-\beta\Jlow/2}\), since \(p_t\le\beta J\).

We adapt the continuity argument of Wu and Yang%
~\cite[Corollary~1.2]{wuyang}. Fix \(0<q<\theta(\beta)\)
and take \(N\) as above for \(K=\{o\}\) and \(\varepsilon=q/2\).
By exhaustion in \(R\),
\[
 \PP_\beta(|C_{o,R}|\ge N)\uparrow
 \PP_\beta(|C_o|\ge N)\ge\theta(\beta)>q.
\]
Fix a finite \(R\ge R_G\) for which the left-hand side exceeds
\(q\). Since the event depends on finitely many bonds, its
probability still exceeds \(q\) at some \(\beta'\in(\beta/2,\beta)\)
by continuity. By the choice of \(N\),
\(\theta(\beta')\ge\theta_R(\beta')>q/2\), so
\(\beta_{\mathsf c}\le\beta'<\beta\). At zero all bonds are closed.
\end{proof}

\begin{maincorollary}\label{cor:continuity}
Under the hypotheses of Theorem~\ref{thm:critical}, \(\theta\) is
continuous on \([0,\infty)\) and
\[
           \lim_{R\to\infty}\sup_{\beta\ge0}
           |\theta_R(\beta)-\theta(\beta)|=0 .
\]
More generally, under the hypotheses of~\cite[Theorem~B(iii)]{midballs},
including local convergence and tightness of the kernel tails,
the percolation probabilities of the approximating models converge
uniformly on \([0,\infty)\) to that of the limit.
\end{maincorollary}

\begin{proof}
By Theorem~\ref{thm:critical} the exception at a finite critical
intensity in~\cite[Theorem~B(iii)]{midballs} disappears. Thus
\(\theta_i(\beta_i)\to\theta(\beta)\) for every sequence of
nonnegative intensities tending to a finite \(\beta\), where
\(\theta_i\) is the percolation probability in the \(i\)-th model.
The constant sequence of models gives continuity. Convergence is
uniform on compact intervals. Otherwise one could choose a subsequence
and intensities in such an interval with
\(|\theta_i(\beta_i)-\theta(\beta_i)|\) bounded away from zero,
and obtain a contradiction by taking a convergent subsequence of
the intensities.

For \(\beta\ge1\) the skeleton constructed above has a common
positive lower bound on its opening probabilities. Thus
\(\PP_\beta(|C_o|\ge n)\to\theta(\beta)\) uniformly there
by~\eqref{eq:uniformtail}. For fixed \(n\) the former probability
tends to one as \(\beta\to\infty\), by opening a fixed skeleton
tree of size \(n\) containing \(o\). Hence \(\theta(\beta)\to1\).
For \(\beta\ge b\) the difference is at most
\(1-\min(\theta_i(b),\theta(b))\) in absolute value. Letting
\(i\to\infty\) and then \(b\to\infty\) gives uniformity on the
whole half-line.
Finally the cutoffs \(J\ind_{\{d_H\le R\}}\) converge locally on
the fixed host, have uniformly small tails by summability and
eventually contain the skeleton in their support.
\end{proof}

\paragraph*{The growth assumption.}
Both theorems fail on \(\Z\) for \(J(x,y)=|x-y|^{-2}\), \(x\ne y\).
By Newman and Schulman~\cite{ns} and Aizenman and Newman~\cite{an},
\(\beta_{\mathsf c}<\infty\) and
\(\beta\theta(\beta)^2\ge1\) whenever \(\theta(\beta)>0\).
See also~\cite[Theorem~1]{dgt}, taking the nearest-neighbour
parameter equal to \(\beta\) and using monotonicity in both
parameters. Indeed a sufficiently large diagonal pair dominates a
percolating pair. Give each bond an independent exponential clock
of rate \(J(x,y)\) and open it when the clock rings. At any fixed
time a finite cluster has finite total incident rate, so almost surely
remains unchanged for some positive time. This gives right continuity
and hence \(\theta(\beta_{\mathsf c})>0\).

At criticality an infinite cluster therefore exists almost surely
by Kolmogorov's zero--one law, since changing finitely many bonds
cannot affect its existence. Fix \(0<\delta<1/2\) and a finite ball
\(K\) with \(\PP_{\beta_{\mathsf c}}(M_K=\infty)>1-\delta\).
For each \(N\), exhaustion gives the same strict bound for
\(\{M_{K,R}\ge N\}\) at some finite \(R\ge1\). For cuts spaced
more than \(R\) apart, the events that all crossing bonds are
closed are independent with the same positive probability. Almost
surely such cuts occur arbitrarily far in both directions, so
\(\theta_R(\beta_{\mathsf c})=0\).
Thus~\eqref{eq:criterion} fails even with a fixed nearest-neighbour
skeleton and a common positive lower bound on its bond probabilities.

\paragraph*{Related results.}
For ordinary Bernoulli bond percolation on infinite connected
locally finite quasi-transitive graphs with \(p_c<1\), the OpenAI
preprint~\cite[Theorem~1.1]{openai} gives an argument for absence of
percolation at criticality.

For symmetric translation-invariant kernels on \(\Z^d\), Berger
needs the power law mentioned above only as a lower bound at large
distances. Pei~\cite[Corollary~1.2]{peilog} treats the case
\(0<\beta_{\mathsf c}<\infty\) and
\(J(0,z)\ge c r^{-2d}[\log(e+r)]^\kappa\) for every \(z\ne0\),
where \(r=\|z\|_\infty\) and \(\kappa>2\).

For faster decay, Angel, de la Riva, Panagiotis and Shi~\cite[Theorem~1.1]{angel}
consider translation-invariant kernels on \(\Z^2\) with reflection
and quarter-turn symmetry and \(J(0,z)\asymp e^{-c|z|}\) for all
\(z\ne0\), with Euclidean distance. Pei~\cite[Theorem~1.1]{pei}
treats kernels on \(\Z^d\), \(d\ge2\), invariant under translations,
coordinate permutations and sign changes, positive on nearest
neighbours and satisfying
\(\liminf_{r\to\infty} r^d\sum_{\|z\|_\infty>r}J(0,z)=0\).

On unimodular transitive weighted graphs, Hutchcroft~\cite{power}
obtained quantitative bounds on critical cluster sizes under a
condition on the number of incident bonds above each small weight.
For polynomial growth of degree \(d\ge2\), Moreno Alonso and
Komjáthy~\cite[Theorem~1.2]{mak} obtain joint continuity, including
at criticality, for limits with automorphism-invariant kernels
comparable at large distances to \(d_H(x,y)^{-d\alpha}\),
\(1<\alpha<2\), under their local convergence and uniform
integrability hypotheses.

On \(\Z^d\), \(d\ge2\), Theorem~\ref{thm:critical} covers in
particular the borderline decay \(J(0,z)\asymp\|z\|_\infty^{-2d}\)
at large distances. Summing over shells of order \(r^{d-1}\)
vertices gives a row tail of order \(r^{-d}\). The theorem also
allows all long bonds to lie along a single axis, provided that
the support as a whole generates the lattice.

\paragraph*{Usage of generative AI.}
I asked OpenAI's Codex whether the middle-box argument of Wu and
Yang~\cite{wuyang} could be combined with the mid-ball exploration
of my earlier paper~\cite{midballs} to remove sprinkling. The first
attempt left a gap for graphs of quadratic growth. I asked Codex
to pursue this case so as to cover the full range of~\cite{midballs}.
Codex developed the mathematical arguments, including the two
approaches to quadratic growth in Sections~\ref{sec:strips}
and~\ref{sec:shells}, and wrote the first draft from its proof
notes. Separate Codex agents examined both the notes and the
manuscript for gaps. At my request, Codex then looked for shorter
proofs, checked the hypotheses of the results invoked, revised the
exposition to distinguish the contributions of the two papers and
prepared the figures. I also obtained a report on an earlier draft
from Claude Opus 5.6 and asked Codex to check its suggestions against
the mathematics and the literature. I am currently checking the proofs and
revising the manuscript line by line.

\section{Strategy of the proof}\label{sec:method}

\subsection{From one size to the next}

Fix a finite cutoff containing the skeleton, suppress it in the notation
and take a skeleton ball \(K\) about \(o\). For a fixed law \(\PP\)
write \(u_n=\PP(M_K\ge n)\). Since \(K\) is finite, \(u_n\) decreases to
the probability that \(K\) meets an infinite cluster. By transitivity,
\[
 u_n-u_{2n}=\PP(n\le M_K<2n)
          \le |K|\,\PP(n\le |C_o|<2n).
\]
As in the size inductions of~\cite[Proposition~4.1]{midballs}
and~\cite[\S2]{wuyang}, the aim is to bound the loss at one step
\emph{assuming} \(u_n\) is close to one. If the bounds are summable
over \(n=N,2N,4N,\ldots\) with small total sum, a sufficiently high
\(u_N\) ensures that the estimate applies at every subsequent step.

Where does the starting probability come from? If~\eqref{eq:uniformtail}
fails, there are laws indexed by \(j\) and sizes \(n_j\to\infty\)
for which the probability of \(n_j\le |C_o|<\infty\) stays bounded
away from zero. For any prescribed error, Lemma~\ref{lem:amplify}
gives, along a subsequence, a fixed ball meeting a cluster of size
at least \(N_j\) with probability within that error of one. Here
\(N_j\) may be smaller than \(n_j\) but still tends to infinity.
The proof bounds the variance of the fraction of vertices in a ball
belonging to clusters of at least a given size, uniformly in the law.

\subsection{How to dispense with sprinkling}

Consider a possible finite root cluster \(S\) of size between \(n\)
and \(2n-1\). In the mid-ball method of Diskin et al.~\cite{derst}
one looks outside
\(S\) for connections to infinite components. At the cutoff under
consideration, the existence of an infinite component is precisely
what is at issue. The long-range exploration of~\cite[Sections~2--3]{midballs}
uses exterior components of a prescribed finite size or larger as
targets. It locates balls on a connected bounded-range skeleton,
but counts possible connections to the targets along bonds of
\emph{all} retained lengths. If the bonds from \(S\) to the targets have
total rate \(w\), an independent sprinkling of duration \(u\) misses
them all with probability \(e^{-uw}\). This estimate gives no
information at \(u=0\).

To compare the root cluster with many potential targets at once,
fix \(a>0\), mark each vertex independently with probability
\(1-e^{-a/n}\) and join the marked vertices to a new vertex \(t\),
called the terminal. Let \(X,Y\) be the clusters of \(o,t\) in
the enlarged graph. The original bonds are unchanged. Conditional
on these bonds, a cluster of size \(l\) avoids \(Y\) with probability
\(e^{-al/n}\). For large fixed \(a\), a ball likely to meet a cluster
of size at least \(n\) is therefore likely to meet \(Y\). Yet a root
cluster in our size interval avoids \(Y\) with probability at least
\(e^{-2a}\). We can thus work on \(\{X\ne Y,\ |X|\ge n\}\). The
marks suppress the contribution of very large clusters without
imposing an upper bound on \(|X|\), which would violate the
monotonicity required in the next step.

Fix a skeleton path, require its starting vertex to belong to \(X\)
and consider a ball at its other end. Following Wu and
Yang~\cite[(2.3)]{wuyang}, we consider separately the contributions
from this ball meeting the same cluster \(X\) and from its meeting
a different cluster, here \(Y\). We control the first by averaging
over the endpoint. For the second we insert a ball halfway along
the path. We call it the \emph{intermediate ball}.

An unconditional bound on the probability that the middle ball
misses both clusters would be of little use. We need the bound
\emph{given} that the two end balls meet \(X\) and \(Y\), respectively,
with \(X\ne Y\) and \(|X|\ge n\), an event which may itself be rare.
We adapt the weighted induction of Wu and Yang~\cite[Lemma~2.1 and \S3]{wuyang}
to two prescribed roots. If the middle ball misses \(Y\) with
probability at most \(\delta\), Lemma~\ref{lem:separation} bounds
the conditional probability of missing both by \(\delta^{1/3}\).
The same estimate applies to the second ball in the initial comparison,
given only the requirements on \(X\) and separation from \(Y\).
Whenever the middle ball meets one cluster, we can compare it with
the end ball meeting the other. Repeated bisection gives a sum of
terms, each concerning a single slightly enlarged ball meeting both
clusters. We call such a ball \emph{mixed}.

To count mixed balls, we adapt the test of Wu and Yang~\cite[Lemma~2.2]{wuyang}.
We ask whether all skeleton edges inside a ball are open. A mixed
ball must fail this test. Following the martingale method of
Hutchcroft~\cite[Proposition~2.4]{hutch}, we explore from \(o\)
twice on the same configuration, first in the whole graph and then
with \(Y\) removed (Figure~\ref{fig:blocks}). Fix a family of disjoint
balls. At each test we add the probability of success minus its
indicator. The first exploration tests the balls meeting \(X\).
On \(X\ne Y\) the second tests just those meeting \(X\) but missing
\(Y\). Thus the common terms cancel, leaving a positive contribution
from every mixed ball.

On \(\{X\ne Y,\ n\le |X|<2n\}\) both sums are complete after at
most \(2n\) tests. Stopping at this bound gives martingales with
bounded increments, hence standard deviations of order at most
\(\sqrt n\). Since the probability of passing each test is bounded
below, this bounds the expected number of mixed balls on the indicated
event by \(O(\sqrt n)\). For each fixed radius we need only a bounded number
of families of disjoint balls. Testing individual bonds instead
bounds the expected sum of opening probabilities between \(X\)
and \(Y\), the counterpart of the interaction \(w\) in the earlier
exploration.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \offset/\second in {0/0,7.2/1}{
 \begin{scope}[xshift=\offset cm]
 \foreach \x/\lab in {1/A,3.2/B,5.4/C}{
   \draw[thin,densely dashed,JGUgrey,rounded corners=3pt]
     (\x-.76,.1) rectangle (\x+.76,2.1);
   \node at (\x,2.36) {\(\lab\)};
 }
 \fill[JGUgrey!16,rounded corners=3pt] (.25,.11) rectangle (1.75,2.09);
 \ifnum\second=0
   \fill[JGUgrey!16,rounded corners=3pt] (2.45,.11) rectangle (3.95,2.09);
 \fi
 \draw[JGUblue,very thick] (0,.74)--(.68,.74)--(1.33,1.36)--(2.84,.62)--(3.55,.62);
 \draw[JGUred,very thick] (2.84,1.57)--(3.55,1.57)--(5.03,1.57)--(5.71,.66)--(6.39,.66);
 \foreach \x/\y in {0/.74,.68/.74,1.33/1.36,2.84/.62,3.55/.62}
   \fill[JGUblue] (\x,\y) circle (2.35pt);
 \foreach \x/\y in {2.84/1.57,3.55/1.57,5.03/1.57,5.71/.66,6.39/.66}
   \draw[JGUred,fill=white,thick] (\x,\y) ++(-2pt,-2pt) rectangle ++(4pt,4pt);
 \node[JGUblue,below] at (0,.68) {\(o\)};
 \node[JGUred,below] at (6.39,.60) {\(t\)};
 \draw[thin,JGUgrey,dotted] (3.55,.69)--(3.55,1.50);
 \draw[black!80] (3.46,1.01)--(3.64,1.19) (3.46,1.19)--(3.64,1.01);
 \ifnum\second=0
   \node at (3.2,-.27) {From \(o\) in the whole graph};
 \else
   \node at (3.2,-.27) {From \(o\) off the cluster of \(t\)};
 \fi
 \end{scope}
}
\end{tikzpicture}
\caption{The two explorations on the same configuration. Circles
belong to \(X\) and squares to \(Y\). The shaded balls
indicate which sets of internal skeleton edges are tested as a block.
Both explorations test \(A\), only the first tests \(B\), and
neither tests \(C\). In \(B\) at least one internal skeleton
edge must be closed since the two clusters are distinct.}
\label{fig:blocks}
\end{figure}

\subsection{Where the growth rate enters}

We sum the comparison over the vertices of \(X\). On our size
interval there are at least \(n\) starting vertices. To make the
contribution from a second ball meeting \(X\) small, we would like
to distribute the endpoints over many more than \(n\) vertices.
At the same time the factor from bisection, multiplied by the
\(\sqrt n\) from the mixed balls, must be small compared with \(n\).

When \(|B_r^H(o)|/r^2\) is unbounded, the growth estimate of Tessera
and Tointon~\cite{growth} gives at least cubic growth of the skeleton.
To see why this suffices, consider \(\Z^3\). A ball of radius
\(L\) has order \(L^3\) vertices. When each ball misses \(Y\) with
probability at most \(1/125\), each bisection replaces one term by at
most \(5/4\) times the sum of two terms. Thus the factor for paths
of length \(L\) is of order at most \(L^{\log_2(5/2)}\).
Taking \(L=\lceil n^{7/20}\rceil\) gives many more than \(n\)
endpoints and a factor \(o(\sqrt n)\). Section~\ref{sec:growth}
constructs suitable walks for every transitive action in this growth
range. Summing over the size intervals bounds the finite cluster
tail. A finite pigeonhole argument using the variance bound above
makes the choice of starting size effective.

On \(\Z^2\), reaching \(n\) distinct endpoints by nearest-neighbour
paths from a common origin requires lengths of order at least \(\sqrt n\). Even a linear
factor in the path length would give a bound of order \(n\) after
multiplication by \(\sqrt n\). This is the obstruction for all
remaining hosts. By the structure theorem of Trofimov and Woess
as stated by Tessera and Tointon~\cite{structure} and the group
growth classification in Lalley~\cite{lalley}, we can partition their vertices into finite cells
indexed by \(\Z^2\) (Section~\ref{sec:cells}). Each translation of
the cell indices is induced by a symmetry of the model, possibly
permuting vertices within cells. No vertices are identified.

\subsection{From finite connections to percolation}

Suppose~\eqref{eq:uniformtail} fails in the quadratic case.
For each \(\eta>0\) it suffices to find a fixed ball about the root
meeting an infinite cluster with probability at least \(1-\eta\)
along a subsequence. Indeed, by averaging the mixed-ball estimate
over cells, Lemma~\ref{lem:near} shows that the probability of this
event together with \(n_j\le |C_o|<\infty\) tends to zero. Taking
\(\eta\) smaller than the assumed lower bound on the finite cluster
tail gives a contradiction.

The sufficient condition we use is that a fixed seed can leave
each of a family of large ellipses with high probability, using
bonds short in the coordinates that turn the ellipse into a disc.
The probability bound is required separately for each ellipse.
Why vary the shape? The kernel need not have any rotational symmetry,
and all likely exits from a disc might lie close to a single line.
Adapting the construction of OpenAI~\cite[Sections~8--9]{openai},
we stretch the region in different directions. In a very elongated
ellipse there are likely exits near the short axis in rescaled
coordinates, since infinite clusters cannot remain in a fixed strip.
As the axis turns, a winding number argument forces some intermediate
shape to admit likely connections in two well-separated directions.

We use these directions to construct corridors along the edges of
an oriented square lattice. As in Pei~\cite{pei}, the length of a
jump matters because a path could pass over a target region.
Demin's path comparison~\cite[Theorem~1.4]{demin}, proved for
bonds in Appendix~\ref{sec:demin}, reduces the problem of
continuing a connection from one region to the next to a bound
valid for every deterministic path reaching the first region.
With short jumps, each such path approaching from a distance visits
many separated vertices near the target. Disjoint skeleton balls
give independent opportunities to connect these vertices to their
translated seeds. This lets us fix the required accuracy of the exit
estimate before choosing the seed and then the jump bound.

A contour argument bounds the probability that the exploration of
corridors terminates. Crucially, Section~\ref{sec:corridors} deduces
the high probability of percolation from the seed using only finitely
many strict inequalities for finite connection events. These persist
under pointwise convergence of the bond probabilities.

\subsection{Obtaining the exit estimates}

Write \(T(s)\) for the sum of opening probabilities from one cell
to cells at \(\ell^\infty\)-distance greater than \(s\).
Section~\ref{sec:end} distinguishes two possibilities along a
subsequence. If these tails tend to zero uniformly, a subsequence
converges to a percolating law. Indeed, the bonds incident to any
fixed finite set can then be coupled to agree with the limit with
high probability. This detects any finite limiting root cluster, so
the positive lower bound on the probability of large clusters forces
percolation in the limit. It suffices to prove the strict finite
inequalities for the limiting law. If a positive amount of
the sum persists beyond every fixed distance, we must work directly
with the varying laws.

\emph{Using long bonds.}
In the latter case, and also for a percolating limit with
\(T(s)\ge c/s\) for some \(c>0\) and all large \(s\), we return to
the comparison of two balls. Initially, at each size the estimate for individual bonds
gives, by weighted averaging, a long displacement for which the
contribution of distinct clusters is small. Repeating this displacement produces
many disjoint translates of a small square of endpoints. This
restores the size induction up to a size slightly larger than the
square of a suitably chosen cutoff \(D\). Beyond this size the
mixed-ball bound suffices even for paths across a strip of width
a large fixed multiple of \(D\). Joining the exterior of the strip
to \(t\) lets us bound the probability of a large cluster remaining
inside. Exits from strips in each direction give the desired exits
from ellipses (Section~\ref{sec:strips}).

\emph{Using the infinite cluster of the limit.}
If \(\liminf_{s\to\infty}sT(s)=0\) for the limiting law,
Section~\ref{sec:shells} chooses an ellipse of nearly minimal area subject to a lower bound
on its width and an upper bound on the mass of omitted bonds. For thin
regions it suffices to retain connections in a finite window from
the seed to two of its translates. For the other shapes, near-minimality
ensures that a fixed fraction of the mass omitted by an inner cutoff
lies in the shell between that cutoff and an outer one.

We now use the two orders of conditioning from the proof of
Lemma~3.1 of~\cite{midballs}. Given both cutoff graphs, colour the
large inner components red or blue independently. By symmetry, red
components account for at least half the exterior interaction with
probability at least one half. In reverse order, we first colour the
large inner components, then explore outside the red components.
The shell bonds to red vertices remain unexamined. They provide the independent trials formerly
supplied by sprinkling. Comparing the two estimates shows that a
large confined cluster is unlikely to have substantial interaction
through the shell with other large components.

Could most of the relevant shell bonds have both endpoints in the
same confined cluster? Measure the positions of the endpoints from
the centre of mass of that cluster. Their difference in the direction
of the bond is its length, bounded below in rescaled coordinates.
Persistent confinement would therefore give a positive contribution
after averaging with the bond probabilities as weights. Yet the two
endpoint contributions cancel to leading order. To see why, set the relative positions to zero
outside the large confined clusters. Any two fixed vertices of the
unique infinite cluster are eventually joined by a retained path,
so the difference of these rescaled vectors tends to zero. Averaging
over distant translates then gives the same mean in both endpoint
orders (Lemma~\ref{lem:shellmix}). For uniqueness we adapt the
boundary count of Burton and Keane~\cite{burtonkeane} to long bonds
by counting open bonds leaving a square of cells. The contradiction
between the two estimates
rules out confinement and gives the remaining exit bound.
\section{Two clusters and an intermediate ball}\label{sec:comparison}

\subsection{Separation with prescribed roots}

In the middle-box lemma of Wu and Yang~\cite[\S3]{wuyang} one looks
for two distinct large clusters. We adapt their weighted induction
to clusters of two prescribed vertices. One of these vertices will
be auxiliary and we impose no size condition on its cluster.

\begin{lemma}\label{lem:separation}
Consider a finite graph with independent bond probabilities in \([0,1]\).
Fix distinct vertices \(o,t\) and denote their clusters by \(X,Y\),
respectively. Let \(\mathcal A,\mathcal B\) be families of vertex
sets closed under taking supersets. For a fixed vertex set \(S\) put
\[
 D=\{X\ne Y,\ X\in\mathcal A,\ Y\in\mathcal B\},\qquad
 V_S=\{S\cap(X\cup Y)=\varnothing\}.
\]
Then
\begin{equation}\label{eq:sep}
              \PP(D\cap V_S)\le \PP(V_S)^{1/3}\PP(D).
\end{equation}
\end{lemma}

\begin{proof}
For nonnegative functions \(f,g\) of vertex sets write
\[
 U=\ind_{D\cap V_S}f(X)g(Y),\qquad
 W=\ind_D\max\{f(X)^2,g(Y)^2\},\qquad z=\PP(V_S).
\]
Following the proof of~\cite[(3.1)]{wuyang}, we show
\(\EE U\le z^{1/3}\EE W\)
for all \(f,g\) by induction on the number of edges with probability
strictly between zero and one. For \(z=0,1\) this follows from
\(U\le\ind_{V_S}W\), which also settles the base case.

Suppose \(0<z<1\). Some edge \(e\) with opening probability
\(0<p<1\) leaves the set reached from \(S\) by deterministic open
edges, since otherwise \(V_S\) would be decided. Put \(q=1-p\).
Use subscripts \(-,+\) for the configurations obtained by closing
and opening \(e\), respectively, with all other states unchanged. Set
\[
 a=(z_-/z)^{1/3},\qquad b=(z_+/z)^{1/3}.
\]
Thus \(a\ge1\ge b\), \(qa^3+pb^3=1\) and \(qa\le1\).
When \(e\) is closed, divide \(f\) and \(g\) by \(a\) on sets containing
an endpoint of \(e\), and denote the resulting variables by primes.
The analogues of~\cite[(3.2)--(3.3)]{wuyang} are
\[
 U_-\le aU'_--(a-1)U_+,\qquad
 a^2W'_-\le W_-+(a^2-1)W_+ .
\]
Indeed, on \(V_{S,+}\) neither cluster touches \(e\), so
\(U_-=U'_-=U_+\). On \(V_{S,-}\setminus V_{S,+}\) at most one
of the two clusters on \(D_-\) can touch \(e\), since one endpoint
already connects to \(S\). Thus \(U_-\le aU'_-\) there and \(U_+=0\).
Off \(V_{S,-}\) all three terms vanish.

For the second inequality consider either cluster on \(D_-\).
If it touches \(e\), the factor \(a^2\) restores its original squared
weight. Otherwise the cluster stays unchanged and distinct from the
other cluster, which can only grow. Hence \(D_+\) holds by monotonicity
and the squared weight is bounded by both \(W_-\) and \(W_+\).

Taking expectations and applying the induction hypothesis with
coefficients \(qa,1-qa\) gives
\begin{align*}
 \EE U &\le qa\EE U'_-+(1-qa)\EE U_+\\
 &\le z^{1/3}\{qa^2\EE W'_-+(1-qa)b\EE W_+\}\\
 &\le z^{1/3}\{q\EE W_-+[q(a^2-1)+(1-qa)b]\EE W_+\}.
\end{align*}
By \(qa^3+pb^3=1\), the difference between \(p\) and the coefficient
in square brackets is
\((1-b)(a-1)(a-b^2)/(a^2+ab+b^2)\ge0\).
This closes the induction. Take \(f=g=1\).
\end{proof}

An upper bound on \(|X|\) would invalidate the argument. For instance,
let \(t\) be isolated and let \(ov\) be the only edge, open with
probability \(1/2\). Taking \(S=\{v\}\) and requiring \(|X|\le1\)
gives \(D=V_S\) of probability \(1/2\), contradicting~\eqref{eq:sep}.

\subsection{Marking the clusters}

For the rest of this section take independent bonds on a countable
locally finite graph containing a connected spanning graph \(G\) of
maximum degree \(\Delta\). We call \(G\) the skeleton and assume that
its edges have opening probabilities at least \(p_0>0\). We need no
transitivity here. Write \(C_x\) for the cluster of \(x\) in these
original or \emph{physical} bonds.

Fix an integer \(n\ge1\), a number \(a_0>0\) and a deterministic
vertex set \(W_0\), possibly empty. Join every vertex of \(W_0\) to
a new terminal \(t\). Independently of the physical bonds, mark each
remaining vertex independently with probability \(1-e^{-a_0/n}\)
and join each marked vertex to \(t\). Write \(X,Y\) for the resulting
clusters of a fixed vertex \(o\) and of \(t\), respectively, and put
\[
                   E=\{X\ne Y,\ |X|\ge n\}.
\]
By independence and countability \(Y\) almost surely contains every
infinite physical cluster. On \(\{X\ne Y\}\) we thus have
\(X=C_o\) with \(|X|<\infty\) almost surely. In fact
\begin{equation}\label{eq:markprob}
 \PP(X\ne Y\mid\text{physical bonds})
     =\ind_{\{C_o\cap W_0=\varnothing\}}e^{-a_0|C_o|/n}.
\end{equation}
We use the convention \(0\cdot\infty=\infty\cdot0=0\).
For \(m\ge n\) it follows that
\begin{equation}\label{eq:marktail}
 \EE[|X|\ind_{E,\ |X|>m}]
 \le \sup_{l>m} l e^{-a_0l/n}
 \le C(a_0)n e^{-a_0m/(2n)} .
\end{equation}

The terminal provides a common target for the large components sought
in the exterior exploration of~\cite[Lemma~3.1]{midballs}. Fix a
family \((K_i)\) of finite vertex sets and \(0<\delta<1\). Suppose
each \(K_i\) has probability at least \(1-\delta/2\) of meeting a
physical cluster of size at least \(n\) or one intersecting \(W_0\).
Choose such a cluster whenever possible before marking. It either
meets \(W_0\) or misses all marks with probability at most \(e^{-a_0}\).
Thus for \(a_0=\log(2/\delta)\),
\begin{equation}\label{eq:terminalmiss}
                 \PP(Y\cap K_i=\varnothing)\le\delta
                 \qquad\text{for every }i .
\end{equation}

To apply Lemma~\ref{lem:separation}, exhaust the vertices by finite
sets containing \(o\). In each approximation the retained vertex
set is called the \emph{interior}. Identify all other vertices with
\(t\), deleting loops and keeping crossing bonds separate. Local
finiteness makes the resulting graph finite. Membership in the wired terminal cluster decreases
almost surely to membership in \(Y\), since a physical cluster
missing \(Y\) is finite and eventually contained in the set. Thus
\(\{X\ne Y\}\) stabilises, as does \(X\) on this event. Bounded
convergence now gives~\eqref{eq:sep} for finite \(S\) and \(D=E\),
also with extra requirements that \(X,Y\) meet prescribed finite sets.

For arbitrary \(a_0>0\) put
\[
 \psi(i,j)=\PP(E,\ X\cap K_i\ne\varnothing,\ Y\cap K_j\ne\varnothing).
\]
If~\eqref{eq:terminalmiss} holds at \(k\), then for every \(i,j\),
\begin{equation}\label{eq:bisect}
     \psi(i,j)\le(1-\delta^{1/3})^{-1}\big(\psi(i,k)+\psi(k,j)\big).
\end{equation}
Indeed, include both intersections in \(D\) and take \(S=K_k\)
in~\eqref{eq:sep}. Since
\(\PP(V_{K_k})\le\PP(K_k\cap Y=\varnothing)\le\delta\),
the probability that \(D\) occurs and \(K_k\) misses both clusters
is at most \(\delta^{1/3}\psi(i,j)\). The two terms
on the right cover the cases when \(K_k\) meets \(Y\) or \(X\),
respectively. If~\eqref{eq:terminalmiss} holds at \(j\), taking
\(D=E\cap\{x\in X\}\) and \(S=K_j\) similarly gives, for \(x\in K_i\),
\begin{equation}\label{eq:second}
 (1-\delta^{1/3})\PP(E,x\in X)
 \le\PP(E,x\in X,X\cap K_j\ne\varnothing)+\psi(i,j).
\end{equation}
We may also replace \(x\in X\) on both sides by
\(X\cap K_i\ne\varnothing\). Taking \(K_k\) in~\eqref{eq:bisect}
to be a ball halfway along a path lets us bisect the path while
keeping the same \(X,Y\).

\subsection{Counting mixed balls and closed bonds}

Call a ball in \(G\) \emph{mixed} if \(X\ne Y\) and it meets both
clusters. We adapt the test of opening a whole block from the torus
estimate of Wu and Yang~\cite[Lemma~2.2]{wuyang}. To count mixed
balls at a prescribed root we compare two explorations on the same
sample, following the martingale argument of
Hutchcroft~\cite[Proposition~2.4]{hutch}, who credits the uniqueness
argument of Aizenman, Kesten and Newman~\cite{akn} for its inspiration.

\begin{lemma}\label{lem:mixed}
In the marked model fix an integer \(s\ge1\) and let \(Z\) count
the vertices whose radius-\(s\) balls in \(G\) are mixed.
There are \(A,c>0\) depending only on \(s,\Delta,p_0\) such that,
for \(m\ge1\) and \(w>0\),
\begin{equation}\label{eq:mixed}
          \PP(X\ne Y,\ |X|\le m,\ Z\ge w)\le A e^{-cw^2/m}.
\end{equation}
\end{lemma}

\begin{proof}
Work in a finite wired graph and take finitely many balls contained
in its interior. Since each radius-\(i\) ball has at most
\(U_i=(1+\Delta)^i\) vertices, we can colour the centres greedily
with \(U_{2s}\) colours so that balls of the same colour are disjoint.
Fix a colour. The block at \(z\) consists of all skeleton edges
internal to the ball about \(z\). Let \(F_z\) be the event that the
whole block is open and put \(q_z=\PP(F_z)\ge q_*=p_0^{\Delta U_s}\).
In both explorations a query of this block adds \(q_z-\ind_{F_z}\)
to the sum.

\emph{Exploration from the root.} Reveal everything except the blocks.
Whenever a ball meets the set reachable from \(o\) by revealed open
bonds and its block is still hidden, query the block and reveal
its bonds. Use a fixed priority order. This procedure queries
exactly the balls meeting \(X\).
Indeed, any open path from \(o\) using an unrevealed block would have
a first unrevealed bond with a reachable endpoint.

\emph{Exploration outside the terminal cluster.} Condition on the
vertex set \(Y\). This event requires that \(Y\) be internally
connected to \(t\) and that all bonds leaving it be closed. The bonds
inside \(Y\setcomp\) therefore retain their product law. If \(o\in Y\)
do nothing. Otherwise run the first procedure in \(Y\setcomp\),
withholding only the blocks whose balls miss \(Y\). This queries
exactly the balls meeting \(X\) and missing \(Y\).

In each exploration stop after \(\lfloor m\rfloor\) queries and pad by
zeros if necessary. Since the next block is chosen before its states
are read, each sum is a martingale starting at zero with increments
bounded in absolute value by one. For the two final sums \(S_1,S_2\)
the Azuma--Hoeffding inequality gives
\(\PP(|S_i|\ge u)\le2e^{-u^2/(2m)}\) for \(u>0\), conditionally
on \(Y\) in the second case and hence also unconditionally.

On \(\{X\ne Y,\ |X|\le m\}\) both sums are complete by disjointness.
Common terms cancel, and every mixed ball has \(F_z\) false since the
skeleton connects the ball internally. Thus \(S_1-S_2\) is the sum
of \(q_z\) over mixed balls of this colour. If at least \(w\) balls
are mixed, some colour has \(S_1-S_2\ge q_*w/U_{2s}\).
A union bound over colours and sums proves~\eqref{eq:mixed} with
\(A=4U_{2s}\) and \(c=q_*^2/(8U_{2s}^2)\).
Pass to the wired limit for the fixed family, then exhaust all centres.
\end{proof}

For long bonds we need the analogue of the sum of rates over
possible contacts in~\cite[\S3]{midballs}. We weight the bonds by
their opening probabilities, which also bound the conditional
variances in the two explorations.

\begin{lemma}\label{lem:weighted}
Fix a deterministic collection of physical bonds with opening
probabilities \(p_e\) summing to at most \(\Lambda<\infty\) at each vertex.
On \(\{X\ne Y\}\) let \(Z_p\) be the sum of \(p_e\) over bonds in
this collection between \(X\) and \(Y\). Put \(Z_p=0\) otherwise.
For \(m\ge n\),
\begin{equation}\label{eq:weighted}
       \EE[Z_p\ind_E]\le 2\sqrt{m\Lambda}+C(a_0)\Lambda n e^{-a_0m/(2n)} .
\end{equation}
\end{lemma}

\begin{proof}
Take a finite subcollection in the interior of a finite wired graph.
Run the two explorations with individual bonds of this subcollection
in place of blocks. Query each withheld bond incident to the reached
set, even if both endpoints are reached, and add
\(p_e-\ind_{\{e\ \text{open}\}}\). In the second exploration withhold
only bonds inside \(Y\setcomp\).

In each exploration stop before the next query would bring the sum
of the probabilities queried above \(m\Lambda\). The choice of bond and
its probability are known before the query. The increment has
conditional mean zero and conditional variance at most \(p_e\).
Thus the martingale increments, padded by zeros, are orthogonal
and each stopped sum has second moment at most \(m\Lambda\).

On \(\{X\ne Y,\ |X|\le m\}\) all queries are completed since their
probabilities sum to at most \(\Lambda|X|\). The difference of the sums
is exactly the weight of the selected bonds between \(X\) and \(Y\),
all of which are closed. Cauchy--Schwarz bounds its expectation on
this event by \(2\sqrt{m\Lambda}\). Pass to the wired limit, then increase
the subcollection to the whole collection. On \(E\cap\{|X|>m\}\)
use \(Z_p\le \Lambda|X|\) and~\eqref{eq:marktail}.
\end{proof}
\section{Growth above quadratic order}\label{sec:growth}

\subsection{From one vertex to a fixed ball}

The following lemma will be used in both growth regimes. It gives a
fixed finite set likely to meet a large cluster, even if the lengths
of the bonds needed to connect the cluster are unbounded.

\begin{lemma}\label{lem:amplify}
Consider independent bonds on a countable vertex set with finite
row sums. For an integer \(n\ge1\) put \(A_x(n)=\{|C_x|\ge n\}\).
For every nonempty finite \(U\),
\begin{equation}\label{eq:var}
 Z_n(U)=\frac{1}{|U|}\sum_{x\in U}\ind_{A_x(n)}
 \quad\text{satisfies}\quad
 \operatorname{Var}Z_n(U)\le\frac{n^2}{|U|}.
\end{equation}
Consider a sequence of such laws and an increasing exhaustion by
nonempty finite sets \(U_r\) such that
\(\mu_{j,n}=\EE_j Z_n(U_r)\) is independent of \(r\).
Suppose \(\mu_{j,n_j}\ge h>0\) for some \(n_j\to\infty\).
On a subsequence, for each \(\delta>0\) there are a fixed \(r\)
and integers \(N_j\to\infty\) such that
\(\PP_j(\exists x\in U_r:|C_x|\ge N_j)\ge1-\delta\) for all large \(j\).
\end{lemma}

\begin{proof}
Fix \(n\), abbreviate \(A_x(n)\) to \(A_x\) and enumerate the
\(n\)-element subsets of the vertex set. On \(A_y\) let \(W_y\)
be the first such set containing \(y\) and internally connected by
open bonds.
Otherwise put \(W_y=\varnothing\).
Given \(C_x=F\) with \(|F|<n\), the bonds outside \(F\) retain
their product law. In the unconditioned graph, if \(A_y\) occurs
and \(W_y\) misses \(F\), then the cluster of \(y\) in the complement
of \(F\) has at least \(n\) vertices. Thus whenever \(\PP(C_x=F)>0\),
\[
 \PP(A_y\mid C_x=F)\ge\PP(A_y)-\sum_{z\in F}\PP(z\in W_y).
\]
For \(y\in F\) the right-hand side is nonpositive. Multiply by
\(\PP(C_x=F)\), sum over \(F\) with \(|F|<n\) and use
\(\ind_{A_x}=1-\ind_{\{|C_x|<n\}}\). For each \(y\) this gives
\begin{align*}
 \sum_{x\in U}\operatorname{Cov}(\ind_{A_x},\ind_{A_y})
 &\le\sum_z\PP(z\in W_y)\sum_x\PP(z\in C_x,\ |C_x|<n)\\
 &=\sum_z\PP(z\in W_y)\EE[|C_z|\ind_{\{|C_z|<n\}}]\le n^2.
\end{align*}
The equality uses \(z\in C_x\iff x\in C_z\), in which case \(C_x=C_z\).
Summing over \(y\in U\) proves~\eqref{eq:var}.

Take a subsequence on which \(\mu_{j,n}\to\mu_n\) for all fixed \(n\).
Then \(\mu_n\downarrow\mu_\infty\ge h\). Fix \(0<\delta<1\) and
choose \(n_0\) with \(\mu_{n_0}-\mu_\infty<\delta h/16\). For all
large \(j\) we have \(\mu_{j,n_0}\ge3h/4\). By~\eqref{eq:var} and
Chebyshev's inequality we can fix \(U=U_r\) large enough that
\(\PP_j(Z_{n_0}(U)<h/2)<\delta/2\) for all such \(j\).
For every fixed \(N\ge n_0\), eventually
\(\EE_j[Z_{n_0}(U)-Z_N(U)]<\delta h/8\).
Markov's inequality then yields \(\PP_j(Z_N(U)=0)<\delta\).
Choosing strictly increasing indices from which these bounds hold
for successive \(N\) gives the required sequence \(N_j\).
\end{proof}

\subsection{Choosing the endpoint of a path}

Suppose now that \(|B^H_r(o)|/r^2\) is unbounded, and let \(G\)
be as in Theorem~\ref{thm:criterion}. By connectivity of \(G\),
transitivity and local finiteness of \(H\), every host edge can be
replaced by a path in \(G\) of uniformly bounded length \(L_0\).
Thus \(B^H_r(o)\subset B^G_{L_0r}(o)\). Write \(B_i(x)=B_i^G(x)\)
and \(b_i=|B_i(o)|\). By Tessera and Tointon~\cite[Theorem~1.12(ii)]{growth}
with dimension parameter two, there is a \(c_0>0\) such that
\[
                          b_i\ge c_0 i^3\qquad(i\ge1).
\]
Indeed, \(G\) is connected, locally finite and transitive. For
sufficiently small \(c_0\), a violation at any scale would imply
\(b_i=O(i^2)\), contradicting the inclusion above.

Fix an integer \(r\ge1\) and put \(K_x=B_r(x)\), \(k=b_r\).
As in Lemma~\ref{lem:mixed} write \(U_i=(1+\Delta)^i\ge b_i\).
To keep track of the threshold, set
\[
 n_*(r)=\left\lceil\max\left\{2,(4U_r/c_0)^{60},
                 (\Delta\log(4U_r))^{20/7}\right\}\right\rceil .
\]
We want to move \(K_x\) away from a finite cluster while bounding,
at each step, the sum over starting vertices of the probabilities
of visiting a given vertex.

\begin{lemma}\label{lem:walk}
For \(n\ge n_*(r)\) put \(m=\lfloor n^{31/30}\rfloor\).
There are laws \(P_x\) on walks \(v_0=x,\ldots,v_L\) in \(G\) of
common length \(L=\lceil n^{7/20}\rceil\), allowing stays, such that
\[
 \sum_x P_x(v_i=z)\le1,\qquad
 \sum_{x\in W}P_x(K_{v_L}\cap W\ne\varnothing)\le |W|/4
           \quad(0<|W|\le m).
\]
The first bound holds for every \(i,z\).
\end{lemma}

\begin{proof}
For the stabiliser \(\Gamma_x\) of \(x\) in \(\Gamma\), write
\(d(x,y)=|\Gamma_x y|=[\Gamma_x:\Gamma_x\cap\Gamma_y]\).
This is finite since the orbit lies on a sphere.
Suppose some oriented edge \((x,y)\) of \(G\) has \(d(x,y)>d(y,x)\).
Its orbit has constant outdegree \(d(x,y)\) and indegree \(d(y,x)\).
Choose uniformly among outgoing edges at each step. The column sums
after \(i\) steps equal \(\rho^i\), where
\(\rho=d(y,x)/d(x,y)\le1-1/\Delta\). Then
\(k\rho^L\le U_r e^{-L/\Delta}\le1/4\). At most \(k|W|\) endpoints have balls
meeting \(W\), giving the second bound.

Otherwise \(d(x,y)=d(y,x)\) for all pairs. Indeed the ratios
\(d(x,y)/d(y,x)\) multiply along paths. For three vertices take
the intersection of their stabilisers, of finite index in each,
and write each ratio as a quotient of indices over this common
subgroup. The intermediate index cancels.

In this case choose the endpoint uniformly
in \(B_L(x)\) and choose uniformly among shortest paths to it,
padding by stays. Each matrix \((P_x(v_i=z))_{x,z}\) is invariant
under \(\Gamma\). Each orbit of ordered pairs contributes equally
to its row and column sums by the index identity. Thus the column
sums are one. For each start the probability in the second bound
is at most \(k|W|/b_L\le U_r/(c_0 n^{1/60})\le1/4\).
\end{proof}

\subsection{A bound on a size interval}

Work first with any finite-range law satisfying~\eqref{eq:class}.
Thus its graph of possible bonds is locally finite. Put
\(u_n=\PP(\exists x\in K_o:|C_x|\ge n)\) and take
\(\delta=1/125\) as in~\cite{wuyang}.

\begin{lemma}\label{lem:fastinterval}
There are explicit constants \(A,c>0\) depending only on
\(\Delta,p_0,r\) such that for every integer \(n\ge n_*(r)\)
with \(u_n\ge1-\delta/2\),
\begin{equation}\label{eq:fastinterval}
              \PP(n\le |C_o|<2n)\le A e^{-c n^{1/30}}.
\end{equation}
\end{lemma}

\begin{proof}
As in Wu and Yang~\cite[(2.3)]{wuyang}, we consider separately
the contributions of one cluster meeting both balls and of two
distinct clusters meeting one ball each.
Use the marking in Section~\ref{sec:comparison} with
\(W_0=\varnothing\), \(a_0=\log(2/\delta)\). By transitivity,
\(u_n\ge1-\delta/2\) gives~\eqref{eq:terminalmiss} for every \(K_x\).

Take \(m,P_x,L\) from Lemma~\ref{lem:walk}. Average~\eqref{eq:second}
with \(i=x\) over \(j=v_L\) under \(P_x\), then sum over \(x\).
On \(E\cap\{|X|\le m\}\) the sum of the probabilities
\(P_x(K_{v_L}\cap X\ne\varnothing)\) over \(x\in X\) is at most
\(|X|/4\) by Lemma~\ref{lem:walk}. For larger clusters use \(|X|\).
Since \(1-\delta^{1/3}=4/5\), this gives
\begin{equation}\label{eq:average}
 (4/5-1/4)\EE[|X|\ind_E]
 \le \EE[|X|\ind_{E,\ |X|>m}]+\sum_x\EE_{P_x} \psi(x,v_L).
\end{equation}
The sums are nonnegative and~\eqref{eq:marktail} gives
\(\EE[|X|\ind_E]<\infty\).

Pad the walks by stays to length \(\widehat L=2^{\lceil\log_2 L\rceil}\).
Repeated bisection in~\eqref{eq:bisect}, as in the middle-box
argument of~\cite[\S2]{wuyang}, gives
\[
 \psi(v_0,v_{\widehat L})\le (5/4)^{\log_2\widehat L}\sum_{i<\widehat L} \psi(v_i,v_{i+1}).
\]
Each summand is bounded by the probability that \(E\) occurs and
\(B_s(v_i)\) is mixed, where \(s=r+1\). Let \(Z\) count all mixed
balls of radius \(s\). By the column bound in Lemma~\ref{lem:walk},
which also holds after padding,
\[
  \sum_x\EE_{P_x}\psi(x,v_L)
    \le \widehat L^{\log_2(5/2)}\EE[Z\ind_E]
    \le 8n^{7/15}\EE[Z\ind_E],
\]
since \((5/2)^3<2^4\) and \(\widehat L\le4n^{7/20}\).
Take \(w=n^{8/15}/32\) and write \(A',c'\) for the constants
of Lemma~\ref{lem:mixed} at radius \(s\), namely
\(4U_{2s}\) and \(p_0^{2\Delta U_s}/(8U_{2s}^2)\).
Since \(Z\le b_s|X|\) on \(E\), that lemma gives
\[
 \EE[Z\ind_E]\le w\PP(E)+b_s m A' e^{-c'w^2/m}
                   +b_s\EE[|X|\ind_{E,\ |X|>m}].
\]
After multiplication by \(8n^{7/15}\) the first term is at most
\(\EE[|X|\ind_E]/4\). Absorbing it in~\eqref{eq:average} leaves
coefficient \(3/10\). Write \(t=n^{1/30}\). Since \(m\ge nt/2\)
and \(a_0=\log250>4\), the tail in~\eqref{eq:marktail} is at most
\(ne^{-t}\), using \(\sup_{l>0}l e^{-a_0 l/(2n)}\le n\).
Also \(w^2/m\ge t/1024\) and \(n^{7/15}m/n\le t^{15}\). Thus
by~\eqref{eq:markprob},
\[
 \PP(n\le |C_o|<2n)\le 250^2\PP(E)
 \le \frac{250^2}{n}\EE[|X|\ind_E]\le C t^{15}e^{-\alpha t},
\]
where \(\alpha=\min(1,c'/1024)\) and
\(C=(10/3)250^2(1+8U_s(1+A'))\).
Maximising \(t^{15}e^{-\alpha t/2}\) gives the assertion with
\(A=C(30/\alpha)^{15}\) and \(c=\alpha/2\).
\end{proof}

\begin{proposition}\label{prop:fast}
Theorem~\ref{thm:criterion} holds when \(|B^H_r(o)|/r^2\) is unbounded.
Given a positive lower bound \(c_0\) in \(b_i\ge c_0 i^3\), a threshold
can be computed from \(c_0,\Delta,p_0,|K|\) and the desired error.
\end{proposition}

\begin{proof}
First take a finite-range law. Fix \(r\) and use the constants of
Lemma~\ref{lem:fastinterval}. Put \(\epsilon_0=1/500\) and
\[
 B_r^*(n)=\frac{A\exp(-cn^{1/30})}
 {1-\exp(-c(2^{1/30}-1)n^{1/30})}.
\]
This bounds the sum of the right-hand sides of~\eqref{eq:fastinterval}
at \(2^jn\), \(j\ge0\), by comparison of successive ratios.

For the ball \(K_o\) it suffices to take any \(n\ge n_*(r)\) with
\(U_r B_r^*(n)\le\epsilon_0\). Indeed, if \(u_n\ge1-\epsilon_0\),
then \(u_{2^jn}\ge1-2\epsilon_0\) for all \(j\ge0\). We use the
size induction of Wu and Yang~\cite[Theorem~1.1]{wuyang}.
While this bound holds, Lemma~\ref{lem:fastinterval} applies since
\(2\epsilon_0=\delta/2\). A union bound over the ball bounds all
decreases so far by \(U_r B_r^*(n)\), proving the claim by induction.
Hence the ball meets an infinite cluster with probability at least
\(1-2\epsilon_0\) and
\[
                    \PP(n\le |C_o|<\infty)\le B_r^*(n).
\]

To obtain a bound for arbitrary seeds, we give a finite version of
the argument in Lemma~\ref{lem:amplify}. Fix \(0<q<1\), put
\(J_0=\lceil4/(\epsilon_0 q)\rceil\) and start with \(m_0=1\).
For \(0\le j<J_0\) choose successively integers \(r_j\ge1\)
and \(m_{j+1}>m_j\) such that
\[
 c_0r_j^3\ge\frac{8m_j^2}{\epsilon_0q^2},\qquad
 m_{j+1}\ge n_*(r_j),\qquad
 B_{r_j}^*(m_{j+1})\le\min(q/2,\epsilon_0/U_{r_j}).
\]
If \(\PP(m_{J_0}\le |C_o|<\infty)\ge q\), all the probabilities
\(\mu_j=\PP(|C_o|\ge m_j)\) are at least \(q\) and some
\(\mu_j-\mu_{j+1}\le1/J_0\) by telescoping. For this \(j\)
take \(U=B_{r_j}(o)\). By transitivity \(\EE Z_m(U)=\PP(|C_o|\ge m)\).
Chebyshev's inequality with~\eqref{eq:var} and Markov's inequality give
\[
 \PP(Z_{m_j}(U)<q/2)\le\frac{4m_j^2}{q^2|U|}\le\epsilon_0/2,\qquad
 \PP(Z_{m_j}(U)-Z_{m_{j+1}}(U)\ge q/2)
          \le\frac{2}{qJ_0}\le\epsilon_0/2.
\]
Thus \(U\) meets a cluster of size at least \(m_{j+1}\) with
probability at least \(1-\epsilon_0\). The ball estimate bounds
the finite tail at \(m_{j+1}\) by \(q/2\), a contradiction.

For a general law, any finite root cluster eventually coincides
with its restriction as the cutoff increases. Fatou's lemma gives
the bound \(q\) at \(m_{J_0}\) also in this case. This proves
\eqref{eq:uniformtail}. For error \(\delta\) in Theorem~\ref{thm:criterion}
use \(q=\delta/(2|K|)\) in the construction and take \(N=m_{J_0}\).
\end{proof}
\section{Hosts of quadratic growth}\label{sec:cells}

It remains to consider \(|B_r^H(o)|=O(r^2)\). To see the difficulty
with the argument of Section~\ref{sec:growth}, consider \(\Z^2\).
A displacement of order \(\sqrt n\) requires at least \(c\sqrt n\)
nearest-neighbour steps. Integrating~\eqref{eq:mixed} gives a bound
of order \(\sqrt n\) on the expected number of mixed balls counted
on \(\{X\ne Y,\ n\le |X|<2n\}\). Even a linear cost in the number
of steps would give a bound of order \(n\). We shall use the long
bonds to choose the displacements and a separate argument to pass
to an infinite cluster.

\subsection{Coordinates on the host}

Write \(|\cdot|\) and \(\|\cdot\|_\infty\) for the Euclidean and
sup norms on \(\R^2\), respectively.

\begin{lemma}\label{lem:cells}
Let \(H,\Gamma,G\) be as in Theorem~\ref{thm:criterion}, with
\(|B_r^H(o)|=O(r^2)\). There is a partition of \(V\) into cells
\(D_b\), \(b\in\Z^2\), of common finite size, such that for every
\(a\in\Z^2\) some \(g_a\in\Gamma\) maps \(D_b\) onto \(D_{b+a}\)
for all \(b\). Write \(\pi(x)=b\) for \(x\in D_b\). For \(F=G,H\)
there is a common \(C<\infty\) such that
\[
  \|\pi(x)-\pi(y)\|_\infty\le C d_F(x,y),\qquad
  d_F(x,y)\le C(1+\|\pi(x)-\pi(y)\|_\infty).
\]
\end{lemma}

\begin{proof}
Apply the theorem of Trofimov and Woess in the form
of~\cite[Theorem~2.1]{structure} to the connected locally finite
graph \(H\) of polynomial growth and the given transitive group
\(\Gamma\). It gives a normal subgroup \(N\) with finite vertex
orbits such that \(Q=\Gamma/N\) acts transitively on the orbit graph
\(H/N\) with finite stabilisers. The elements of \(Q\) moving the
image of \(o\) by at most one graph step form a finite symmetric
generating set.

The orbit map takes each host ball onto the corresponding quotient
ball. Indeed a path lifts from any preimage of its starting vertex
since \(N\) acts transitively on each fibre. Likewise the word ball
in \(Q\) maps onto the ball of the same radius about the image of
\(o\). At each step pull the next edge back by the inverse of the
current group element and multiply on the right by a generator
realising that step. Both maps have fibres of uniformly bounded size
by transitivity and finiteness of the stabilisers in \(Q\). Thus
\(Q\) is infinite with superlinear and at most quadratic growth.

By Lalley~\cite[Theorem~15.4.1]{lalley}, an infinite finitely generated
group with word balls of size \(O(r^2)\) has a subgroup of finite index
isomorphic to \(\Z\) or \(\Z^2\). The first possibility would give
linear growth.
Indeed, writing elements as \(z^k u\) for a generator \(z\) of the
cyclic subgroup and a right coset representative \(u\), multiplication
on the right by a generator of \(Q\) changes \(k\) by a bounded amount.

Identify the resulting finite-index subgroup with \(\Z^2\). It acts
freely on \(H/N\) since the stabilisers are finite, and has finitely
many orbits. Take one representative of each orbit, including the
image of \(o\). Let \(D_b\) be the union of the fibres above the
translates of these representatives by \(b\). This gives the partition,
and any preimage of \(a\) in \(\Gamma\) serves as \(g_a\).

For either graph \(F\), translate the first endpoint of an edge into
\(D_0\) and use finite degree there to bound its cell displacement.
Conversely, distances within a cell or between neighbouring cells are
uniformly bounded by connectivity and finiteness of the reference
cells. Concatenate these paths along the coordinate directions.
\end{proof}

\subsection{The cell model}

Label the vertices of each cell by a common finite set \(I\) of
size \(d_0\ge1\). We now work on \(V=\Z^2\times I\), with
\(D_b=\{b\}\times I\) and \(\pi(x)=b\) for \(x\in D_b\).
A \emph{lift} of translation by \(a\in\Z^2\) is a bijection of
\(V\) mapping \(D_b\) onto \(D_{b+a}\) for every \(b\).

Take independent bonds with symmetric probabilities \(p(x,y)\in[0,1]\),
zero diagonal and finite row sums. We make the following assumptions.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item There is a connected graph \(G\) on \(V\), again called the
  skeleton, with \(p(x,y)\ge p_0>0\) and
  \(\|\pi(x)-\pi(y)\|_\infty\le b_*\) on every edge.
  If \(\|\pi(x)-\pi(y)\|_\infty\le1\), then \(d_G(x,y)\le l_*\).
\item Every translation has a lift preserving both \(p\) and \(G\).
\end{enumerate}
We call these the \emph{cell hypotheses}. We may take \(b_*,l_*\)
positive integers and \(p_0<1\). From now on we use only lifts
preserving \(p\) and \(G\). They may permute the labels within
cells and need not be consistent under composition.
The maximum degree of \(G\) is at most \(d_0(2b_*+1)^2\).
By Lemma~\ref{lem:cells} the cell hypotheses hold for all the laws
in Theorem~\ref{thm:criterion} on the given host of quadratic growth.

For \(m,s\ge0\) and \(z\in\Z^2\) put
\[
 S_m=\{x:|\pi(x)|\le m\},\qquad
 t_z=\sum_{x\in D_0,\,y\in D_z}p(x,y),\qquad
 T(s)=\sum_{\|z\|_\infty>s}t_z .
\]
By the lifts, the sum defining \(t_z\) is unchanged if \(D_0,D_z\)
are replaced by \(D_b,D_{b+z}\). At \emph{cell cutoff} \(D\) we retain
precisely the pairs with \(\|\pi(x)-\pi(y)\|_\infty\le D\).

\begin{proposition}\label{prop:cell}
For fixed \(d_0,b_*,l_*,p_0\), under the cell hypotheses,
\[
       \lim_{n\to\infty}\sup_{p,G,x}\PP_p(n\le |C_x|<\infty)=0 .
\]
The supremum allows the skeleton and the lifts to vary.
\end{proposition}

We say that percolation occurs if there is an infinite cluster with
positive probability. Changing finitely many bonds does not affect
the existence of an infinite cluster, so in this case one exists
almost surely by Kolmogorov's zero--one law.
We shall use the mass transport principle at the level of cells.
If the mass \(M(x,y)\ge0\) sent from \(x\) to \(y\) is equivariant
under the lifts, then \(\EE\sum_{x\in D_b,\,y\in D_c}M(x,y)\) depends
only on \(c-b\). Summing over displacements shows that the expected
total sent from \(D_0\) equals the expected total received there.

\begin{lemma}\label{lem:near}
Under the cell hypotheses, for each integer \(s\ge1\) there is a constant
\(C_s\) depending only on \(s,d_0,b_*,l_*,p_0\) such that for every
vertex \(x\) and integer \(n\ge1\),
\[
 \PP_p(n\le |C_x|<\infty,\ B_s^G(x)\text{ meets an infinite cluster})
                  \le C_s n^{-1/2}.
\]
\end{lemma}

\begin{proof}
First suppose the law has finite range in cell coordinates. Use
the marks of Section~\ref{sec:comparison} with \(a_0=1\) and
\(W_0=\varnothing\), and let \(Y\) be the cluster of the terminal \(t\).
Each vertex \(x\) for which
\[
     n\le |C_x|<2n,\qquad C_x\cap Y=\varnothing,\qquad
                       B_s^G(x)\cap Y\ne\varnothing
\]
sends one unit of mass divided equally among the vertices of \(C_x\).
If \(y\) receives mass then \(C_y\) is disjoint from \(Y\) and has
size less than \(2n\). Each sender to \(y\) is the centre of a mixed
ball for the roots \(y,t\) and contributes at most \(1/n\).
Integrating~\eqref{eq:mixed} over the number of mixed balls gives
an expected mass of at most \(C/\sqrt n\) at \(y\). Summing over
\(D_0\) and using the lifts, the probability that a given vertex
sends mass is at most \(d_0 C/\sqrt n\).

For a general law increase the cell cutoff from \(b_*\) to infinity,
using the same bonds and marks. Suppose \(n\le |C_x|<2n\), the cluster
is unmarked and \(B_s^G(x)\) meets an infinite cluster. The finite
cluster eventually agrees with its restriction, and almost surely the
ball has a finite open path to a mark in the infinite cluster. Thus
\(x\) sends mass at every sufficiently large cutoff. Fatou's lemma
bounds the probability of this event by \(d_0 C/\sqrt n\).
Given the physical bonds, a cluster on the size interval avoids all
marks with probability at least \(e^{-2}\). Multiply the bound by
\(e^2\) and sum over the intervals \([2^jn,2^{j+1}n)\), \(j\ge0\).
\end{proof}

Thus if Proposition~\ref{prop:cell} fails along a sequence, it suffices
to find, for any prescribed error, a fixed ball meeting an infinite
cluster with high enough probability along a subsequence. The next
three sections give the estimates needed for this step. We complete
the proof in Section~\ref{sec:end}.
\section{From short jumps to percolation}\label{sec:corridors}

In the cell coordinates of Section~\ref{sec:cells}, let \(G(P,a)\)
retain the bonds with \(|P(\pi(x)-\pi(y))|\le a\), where \(P\) is
an invertible linear map of \(\R^2\) and \(a>0\). Write
\[
 X(P,a,m)=\{S_m\leftrightarrow\{y:|P\pi(y)|\ge1\}
                       \text{ in }G(P,a)\}.
\]
We vary the ellipse \(\{|Pz|<1\}\) by taking \(P=QB\) for a fixed
invertible \(B\) and letting \(Q\) range over the family \(\mathcal Q\)
of symmetric positive definite maps of operator norm one. Operator
norms are Euclidean unless specified otherwise.

\begin{proposition}\label{prop:exit}
For every \(0<\eta<1\) there is a \(\delta_0=\delta_0(\eta)>0\)
with the following property. Given \(d_0,b_*,l_*,p_0\) as in
Section~\ref{sec:cells} and \(m\ge0\), there exists \(a_*>0\) such
that for every \(0<a\le a_*\) and every invertible \(B\) of
sufficiently small norm, the bound
\begin{equation}\label{eq:exit}
            \inf_{Q\in\mathcal Q}\PP(X(QB,a,m))\ge1-\delta_0
\end{equation}
implies that, for some \(Q\in\mathcal Q\), \(S_m\) meets an infinite
cluster in \(G(QB,2a)\) with probability at least \(1-\eta\).
The bound on \(\|B\|\) depends only on
\(\eta,d_0,b_*,l_*,p_0,m,a\).

For any sequence of cell laws with the same data and bond probabilities
converging pointwise to those of the given law, the conclusion holds
with the same \(Q\) for all sufficiently large indices. Here \(a,B,m\)
are fixed and the lifts may vary along the sequence.
\end{proposition}

We first show that two suitable directions of exit suffice to continue
the exploration indefinitely. Then we choose an ellipse giving both
directions. We adapt the construction of~\cite[Sections~8--9]{openai}.
As in the argument with thick faces in~\cite[Lemmas~3.2--3.3]{pei},
we must control the jumps relative to the target sets. The path
comparison of Demin~\cite[Theorem~1.4]{demin} lets us choose the
required exit probability before specifying the jump bound. We
give the bond argument in Appendix~\ref{sec:demin}. The stronger
cube-root estimate of Feng~\cite[Theorem~2]{feng} would also suffice.

\subsection{Two finite connection estimates}

Fix \(0<\eta<1\) and a finite symmetric set of allowed displacements
in \(\Z^2\). Retain exactly the bonds with these displacements.
For an invertible linear map
\(\Phi\) use the coordinates
\[
                  w(x)=(t(x),z(x))=\Phi\pi(x).
\]
We call \(t\) time and \(z\) height. In this subsection distances
are measured in the sup norm in these coordinates. A region denotes
its vertex preimage, and connections in it use the induced graph
of the restriction.

Put
\[
 \mu=\tfrac14,\quad W=80,\quad J=500,\quad l=2048,\quad
 T_0=l+\tfrac12,\quad \omega=\frac1{200(l+3)},\quad h=\omega/10 .
\]
Choose \(\eps\in(0,1)\) so small that
\(\eps/4+\sum_{j\ge1}4^j\eps^{j/4}<\eta\) and put
\[
 \delta=\eps/4,\qquad \kappa=\frac{\eps\delta}{8(l+1)},\qquad
 \chi=\exp(-4/\kappa).
\]
For an integer \(k\ge1\) set \(d=h/(2k)\) and \(\rho=h/(4k)\).
For \(y\in V\) and \(\tau=\pm1\), let
\[
 N_y=\{x:\|w(x)-w(y)\|_\infty\le12\},\qquad
 U_y^\tau=\{x:\|w(x)-w(y)-(1,\tau)\|_\infty\le \omega/4\}.
\]

\begin{lemma}\label{lem:corridor-test}
Suppose that every allowed displacement has length at most \(\rho\)
in the \(w\)-coordinates. Let \(o\) be a vertex of the central cell
and \(o\in S\subseteq\{y:\|w(y)\|_\infty\le h\}\).
Suppose for each sign \(\tau\) that
\begin{equation}\label{eq:corridor-seed}
              \PP(S\leftrightarrow U_o^\tau\text{ in }N_o)>1-\kappa .
\end{equation}
For every deterministic \(k\)-tuple \(y_1,\ldots,y_k\) of diameter
at most \(100\) and pairwise distances at least \(d\), and every
choice of signs \(\tau_i\), suppose further that
\begin{equation}\label{eq:corridor-contacts}
 \PP\big(\exists i:\ y_i\leftrightarrow U_{y_i}^{\tau_i}
                    \text{ in }N_{y_i}\big)>1-\chi .
\end{equation}
Then \(S\) intersects an infinite cluster in the restriction with
probability at least \(1-\eta\).
\end{lemma}

\begin{proof}
\emph{Corridors.}
Place each site \(v=(i,j)\in\Z_{\ge0}^2\) of layer \(i+j\) at
\(c_v=((i+j)T_0,(i-j)\mu T_0)\). Its children \((i+1,j),(i,j+1)\)
have displacements \((T_0,\sigma\mu T_0)\), \(\sigma=\pm1\).
In coordinates relative to \(c_v\) define the box \(Q_v\) and
the target \(M_v\) by
\[
 Q_v=\{|t|\le J,\ |z|\le\mu J+W\},\qquad
 M_v=\{0\le t\le\rho,\ |z|\le40\}.
\]
The corridor \(D_{vx}\) to the child \(x\) of sign \(\sigma\)
is the union of \(Q_v,Q_x\) and the tube
\[
                  \{0\le t\le T_0,\ |z-\sigma\mu t|\le W\}.
\]
Write \(E_{vx}\) and \(F_v\) for the edge sets induced on \(D_{vx}\)
and \(Q_v\), respectively. Unions of these edge sets include no
additional bonds.

Distinct corridors are disjoint unless they share an endpoint \(v\),
in which case their intersection is \(Q_v\). Indeed, the boxes are
disjoint since \(T_0>2J\) and \(2\mu T_0>2(\mu J+W)\). Within time \(J\)
of either endpoint a tube lies in the corresponding box. Thus it
suffices to compare tubes between the same two layers. Parallel axes
have height difference at least \(2\mu T_0\). For opposite slopes the
signed height difference changes by \(\pm2\mu T_0\) and is a multiple
of \(2\mu T_0\) at both ends. The tubes can therefore overlap only
within time \(W/\mu<J\) of a common endpoint.

\smallskip\noindent\emph{Crossing one corridor.}
To pass from \(A_0=M_v\) to \(A_{l+1}=M_x\) use the intermediate
sets below, still relative to \(c_v\). For \(0\le i\le l\) let
\(b_i=\max(2,40-i/2)\) and put
\[
 A_i=\{|t-i|\le(i+1)\omega,\ |z-\sigma\mu i|\le b_i\},
 \qquad 1\le i\le l .
\]
Let \(y\) be within distance \(h\) of \(A_i\), \(0\le i\le l\).
Then \(N_y\subset D_{vx}\). In fact its points differ from
\((i,\sigma\mu i)\) by at most \(13\) in time and \(40+h+12\) in
height. Between the endpoint times their height differs from the
axis by at most \(40+h+12+13\mu<W\). Outside these times they are
within time \(13\) of the nearer endpoint and the same height bound
applies relative to that endpoint.

For \(i<l\) choose a sign \(\tau\) with
\(\tau(z(y)-\sigma\mu i)\le0\). Then \(U_y^\tau\subset A_{i+1}\).
The time error increases by at most \(h+\omega/4<\omega\), starting with
\(\rho<\omega\) at \(i=0\). The new height error is at most
\[
           \max(1+\mu,b_i+h-1+\mu)+\omega/4\le b_{i+1}.
\]
At \(i=l\) either sign works. A path from \(y\) to \(U_y^\tau\)
in \(N_y\) starts before \(T_0\) and ends beyond it. Its first vertex
at or beyond \(T_0\) has time in \([T_0,T_0+\rho]\) and height within
\(2+h+12+\mu/2<40\) of the child centre, so it meets \(M_x\).

Join an auxiliary vertex \(*\) to every vertex of \(S\) by a
deterministically open edge. Consider any finite union of the above
edge sets containing \(E_{vx}\), together with these auxiliary edges.
Use independent bonds with the prescribed probabilities on \(E_{vx}\)
and arbitrary probabilities in \([0,1]\) on the other original edges.
For \(0\le i\le l\) with \(S\) at distance greater than \(h\) from
\(A_i\), we claim
\begin{equation}\label{eq:corridor-transfer}
     \PP(*\leftrightarrow A_i,\ *\not\leftrightarrow A_{i+1})
                           \le\kappa .
\end{equation}
If \(\PP(*\leftrightarrow A_i)=0\) there is nothing to prove.
Otherwise apply Lemma~\ref{lem:path} with \(o=*\), \(A=A_i\) and
\(T=A_{i+1}\). Fix any deterministic simple path from \(*\) stopped
at its first visit to \(A_i\). Even a bond fixed closed is allowed
on this path. After the first edge every step changes the distance to \(A_i\)
by at most \(\rho\). For \(j=1,\ldots,k\) take the first vertex
at distance at most \((k-j)h/k\) from \(A_i\). Its distance differs
from this level by at most \(\rho\), so the selected vertices are
pairwise at least \(h/k-\rho\ge d\) apart. Their diameter is less
than \(100\) by the dimensions of \(A_i\), and their neighbourhoods
\(N_y\) lie in \(D_{vx}\).
With the signs chosen above,~\eqref{eq:corridor-contacts} bounds the
probability of no connection from the path to \(A_{i+1}\) by
\(\chi\) in the unconditioned graph. Consequently
\[
 \PP(*\not\leftrightarrow A_{i+1}\mid *\leftrightarrow A_i)
 \le \frac{4}{4+\log(1/\chi)}=\frac{\kappa}{1+\kappa}<\kappa ,
\]
which proves~\eqref{eq:corridor-transfer}.

\smallskip\noindent\emph{Exploration.}
Test the root \(v=(0,0)\) first, then proceed layer by layer in a
fixed order. Each tested site is declared good or failed by the rule
below. Test a nonroot site \(v\) if and only if it has a good parent,
choosing one such parent \(u\) by a fixed rule. At the root reveal
\(E_v=F_v\), and at each later test reveal \(E_v=E_{uv}\).

Let \(I\) be the previously revealed edge set together with the
auxiliary edges. Let \(\mathcal I\) and \(\mathcal F\) be the
\(\sigma\)-fields generated by the revealed bonds and their states
before and after revealing \(E_v\), respectively.
Put
\[
 G_v=\{*\leftrightarrow M_v\text{ in } I\cup E_v\},\qquad
 q_{v,x}=\PP(*\leftrightarrow M_x\text{ in } I\cup E_v\cup E_{vx}
                 \mid\mathcal F)
\]
for each child \(x\). Declare \(v\) good if \(G_v\) occurs and
\(q_{v,x}\ge1-\delta\) for both children. Otherwise the test fails.
The decisions at each step depend only on the finitely many revealed
states, since computing \(q_{v,x}\) reveals no further bonds.
Conditionally on either \(\sigma\)-field the unexamined bonds
therefore retain their product law. Figure~\ref{fig:corridors}
shows which bonds the test at \(v\) reveals.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=5.1cm,y=5.1cm,font=\small,
    past/.style={draw=JGUgrey,fill=JGUgrey!32,semithick},
    present/.style={draw=JGUred,fill=JGUred!8,very thick},
    future/.style={draw=JGUgrey,dashed,semithick}]
 \pgfmathsetmacro{\boxx}{500/2048.5}
 \pgfmathsetmacro{\boxy}{205/2048.5}
 \pgfmathsetmacro{\tube}{80/2048.5}
 \foreach \tbase/\zbase/\slope/\state in
   {0/0/-.25/past,0/0/.25/present,1/.25/-.25/future,1/.25/.25/future}{
   \draw[\state]
     (\tbase+\boxx,{\zbase+\slope*\boxx-\tube}) --
     (\tbase+1-\boxx,{\zbase+\slope*(1-\boxx)-\tube}) --
     (\tbase+1-\boxx,{\zbase+\slope*(1-\boxx)+\tube}) --
     (\tbase+\boxx,{\zbase+\slope*\boxx+\tube}) -- cycle;
 }
 \foreach \tx/\sz/\lab/\state in
   {0/0/u/past,1/-.25/w/past,1/.25/v/present,2/0/x/future,2/.5/y/future}{
   \draw[\state] (\tx-\boxx,\sz-\boxy) rectangle (\tx+\boxx,\sz+\boxy);
   \node at (\tx,\sz) {\(Q_{\lab}\)};
 }
 \foreach \ly/\state/\lab in
   {.54/past/{Examined before \(v\)},.415/present/{Examined at \(v\)},
    .29/future/{Still unexamined}}{
   \draw[\state] (-.23,\ly-.028) rectangle (-.105,\ly+.028);
   \node[anchor=west] at (-.082,\ly) {\lab};
 }
\end{tikzpicture}
\caption{Testing \(v\) after its sibling \(w\), with common parent
\(u\) at the origin. Time increases to the right. Before the test,
the examined bonds in \(E_{uv}\) are precisely those in \(F_u\).
The test reveals \(E_{uv}\setminus F_u\), including the bonds
\(F_v=E_{vx}\cap E_{vy}\) shared by the outgoing corridors.}
\label{fig:corridors}
\end{figure}

We estimate the failure probability given \(\mathcal I\). At the
root \(G_v\) is certain since \(o\in S\cap M_v\). At any other
test \(E_{uv}\) meets \(I\) precisely in \(F_u\), which was revealed
when \(u\) became good. Indeed no previously revealed corridor has
endpoint \(v\). By corridor separation, the intervening reveals
leave \(E_{uv}\setminus F_u\) unexamined and can only add available
paths. Hence \(\PP(G_v\mid\mathcal I)\ge q_{u,v}\ge1-\delta\).

For each child \(x\), all of \(E_{vx}\), including \(F_v\), is
unexamined before the test at \(v\). This again follows from
separation since no earlier corridor has endpoint \(v\) or \(x\).
In \(I\cup E_v\cup E_{vx}\) we claim
\[
  \EE[\ind_{G_v}(1-q_{v,x})\mid\mathcal I]
   =\PP(G_v,\ *\not\leftrightarrow M_x\mid\mathcal I)
   \le(l+1)\kappa .
\]
The equality uses that \(G_v\) is decided by \(\mathcal F\).
For \(v\ne(0,0)\) the seed is farther than \(h\) from every
\(A_i\), \(0\le i\le l\), by time separation. On \(G_v\) the source
is connected to \(A_0=M_v\) in the enlarged graph. If it is not
connected to \(A_{l+1}=M_x\), there is an \(i\) for which it is
connected to \(A_i\) but not to \(A_{i+1}\). Sum~\eqref{eq:corridor-transfer}
over these \(l+1\) possibilities. At the root, \(N_o\subset D_{vx}\) and \(U_o^\sigma
\subset A_1\), so~\eqref{eq:corridor-seed} bounds the probability
of missing \(A_1\) by \(\kappa\). For \(1\le i\le l\) use
\eqref{eq:corridor-transfer} as before.

By Markov's inequality, the conditional probability of \(G_v\)
and a failure of either inequality \(q_{v,x}\ge1-\delta\) is at
most \(2(l+1)\kappa/\delta=\eps/4\). Thus the root fails with
probability at most \(\eps/4\), and at each subsequent test the
conditional failure probability is at most \(\delta+\eps/4\le\eps\).

\smallskip\noindent\emph{The boundary of the good sites.}
Condition on the root being good. By successive conditioning,
the probability that \(j\) specified nonroot sites are all tested
and fail is at most \(\eps^j\). If the set of good sites is finite,
orient the boundaries of their unit squares counterclockwise in
the index plane and cancel shared edges. The remaining graph has
equal in- and out-degrees, so it decomposes into closed directed
trails. The west edge of the root square remains. Follow its trail
starting with that edge. Exactly half the steps go up or left by
closure. Each has a good square on its left and a child on its
right that was tested and failed. Each child occurs at most twice,
once per parent. A trail of length \(j\) therefore prescribes at
least \(j/4\) distinct failed sites.

There are at most \(4^j\) such trails. Including failure at the root,
the probability of finitely many good sites is at most
\(\eps/4+\sum_{j\ge1}4^j\eps^{j/4}<\eta\). Otherwise \(*\) reaches
targets \(M_v\) at unbounded times. Since the seed is finite, removing
\(*\) leaves an infinite cluster meeting \(S\).
\end{proof}

For fixed \(\Phi,k,S\) and allowed displacements,
\eqref{eq:corridor-seed} and~\eqref{eq:corridor-contacts} persist
under pointwise convergence to a law satisfying them. Indeed, each
law uses its own lifts to reduce the tuples to those with \(y_1\in D_0\).
The resulting list is finite since \(\Phi\) is invertible and the
cells are finite. Each inequality is strict and involves only finitely
many bonds, so continuity applies even at probabilities zero and one.

\subsection{Exits in two directions}

We first rule out an infinite cluster confined to a fixed strip.
The restriction in the next lemma need not preserve the lifts.

\begin{lemma}\label{lem:stripescape}
Under the cell hypotheses, in any deterministic restriction retaining
the skeleton, almost surely no infinite cluster is contained in a
given strip \(\{x:|u\cdot\pi(x)|\le R\}\) with \(|u|=1\) and \(R<\infty\).
\end{lemma}

\begin{proof}
Choose \(r\) large enough for every skeleton ball of radius \(r\)
to reach outside the strip. Indeed some coordinate vector has
absolute scalar product at least \(1/\sqrt2\) with \(u\). We can
move in either direction along that coordinate in at most \(l_*\)
skeleton edges per cell.

By greedy enumeration choose a maximal family of centres at pairwise
skeleton distances greater than \(2r\). Assign each vertex to a nearest
centre, breaking ties by the enumeration. Each part contains the
radius-\(r\) ball of its centre and lies in the radius-\(2r\) ball.
It is connected since every vertex on a shortest path to the chosen
centre has the same assignment by the triangle inequality and the
tie rule. Thus the parts have bounded size and each meets the exterior.

Fix a vertex \(x\) and exhaust \(V\) by finite unions of whole parts
containing \(x\). In each induced graph explore the cluster of \(x\).
On first reaching a part, including the initial one, reveal all its
internal skeleton edges. Test other edges only when incident to a
reached vertex. Thus at a first visit the internal skeleton edges
are still unexamined. By the size bound and \(p_0\), their conditional
probability of all being open is at least some \(c>0\), independent
of the part and the finite union. This event forces an exit.
By successive conditioning, the probability of reaching at least
\(j\) parts without leaving the strip is at most \((1-c)^j\).

If the cluster of \(x\) in the restriction is infinite and confined
to the strip, then for each fixed \(j\) it reaches at least \(j\)
parts in all sufficiently large unions, by finite path witnesses.
By Fatou's lemma the probability of this event is at most
\((1-c)^j\). Let \(j\to\infty\) and take the union over \(x\).
\end{proof}

We parametrise \(\mathcal Q\) by
\[
         Q_{L,v}=vv^{\mathsf T}+L^{-1}(\mathrm{Id}-vv^{\mathsf T}),
                \qquad L\ge1,\quad |v|=1 .
\]
For \(P=Q_{L,v}B\) let \(Y(P,a,m,v)\) be the event of a path as in
\(X(P,a,m)\) whose first exit vertex \(y\) satisfies
\(|u\cdot P\pi(y)|<1/10\), where \(u\) is a unit vector perpendicular
to \(v\). In \(B\)-coordinates the ellipse has semiaxes \(1,L\) along
\(v,u\), respectively. We need an exit with small component along
the long axis after rescaling.

\begin{lemma}\label{lem:short-axis}
Fix the cell law, \(a>0,m\ge0\) and an invertible \(B\) with
\(m\|B\|<1\) and \(\sqrt2 b_*\|B\|<a\). Then
\[
    \lim_{L\to\infty}\sup_{|v|=1}
        \PP\big(X(P,a,m)\setminus Y(P,a,m,v)\big)=0,\qquad P=Q_{L,v}B .
\]
\end{lemma}

\begin{proof}
Given \(L_i\to\infty\) and directions \(v_i\), take a subsequence
with \(v_i\to v\). Write \(P_i=Q_{L_i,v_i}B\). By countability we
may further suppose that the indicators of membership in
\(\{|P_i\pi|<1\}\) and of retention of all pairs in \(G(P_i,a)\)
converge pointwise. The limiting domain contains \(S_m\) and lies in
the closed strip \(\{|v\cdot B\pi|\le1\}\). The limiting restriction
on the whole vertex set contains the skeleton. We need no convention
on the boundary of the limiting strip.

Couple the restrictions by using the same bonds. If the limiting
graph contains an open path from \(S_m\) out of the limiting domain,
stop it at its first exit. This finite path is eventually an exit
for \(P_i\) and its endpoint \(y\) satisfies
\(|u_i\cdot P_i\pi(y)|\le |B\pi(y)|/L_i\to0\) for any unit vector
\(u_i\perp v_i\). Otherwise the set reached from \(S_m\) in the
limiting graph is almost surely finite by Lemma~\ref{lem:stripescape}.
It has only finitely many incident open bonds in the full law by
summability. Their retention and the domain membership of all reached
vertices stabilise, so eventually there is no exit. Bounded convergence
along this subsequence proves the assertion, since any sequence
violating uniformity admits the same extraction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:exit}]
\emph{Choice of parameters.}
Use the constants of Lemma~\ref{lem:corridor-test} for the prescribed
\(\eta\). Set
\[
             \alpha=\omega/16,\qquad \alpha_0=\alpha/10,\qquad
             \gamma=\chi/8 .
\]
Cover the unit circle by \(q\) open Euclidean balls of radius \(\alpha_0\)
centred at unit vectors \(u_1,\ldots,u_q\), and set
\(\delta_0=\gamma^q/4\). These choices use only \(\eta\).

Now fix the cell data and \(m\). Choose \(r\) so that for every
vertex \(y\) the skeleton ball \(B_r^G(y)\) contains
\(S_m(y)=\{x:|\pi(x)-\pi(y)|\le m\}\), using the distance bound
\(l_*\) between neighbouring cells. The probability that all internal
skeleton edges of this ball are open is at least \(\xi>0\) uniformly
in the law and \(y\), by the degree bound and \(p_0\). Choose \(k\)
so large that \(4/(k\xi)<\chi/2\), take \(d,\rho\) as in
Lemma~\ref{lem:corridor-test} and put \(a_*=\min(\alpha_0,\rho/8)\).
The covering number \(q\) is unchanged by this last choice.

Fix \(0<a\le a_*\) and assume~\eqref{eq:exit}. Take \(\|B\|\)
small enough that
\[
      4m\|B\|<h,\qquad
      \sqrt2 b_*\|B\|<a,\qquad 4\sqrt2 r b_*\|B\|<d/3 .
\]
By Lemma~\ref{lem:short-axis} choose \(L_*>1\) such that at \(L=L_*\)
the probability of \(X\setminus Y\) is at most \(\delta_0\) for
every \(v\). We need no uniform bound on this aspect ratio.

\smallskip\noindent\emph{Choosing a shape.}
Identify unit vectors with unit complex numbers. On the closed unit
disc \(\mathbb D\) use the continuous family
\[
 P_z=Q_{1+|z|(L_*-1),v}B,\qquad v^2=z/|z|\quad(z\ne0),
                    \qquad P_0=B .
\]
The two choices of sign give the same map, and \(Q_{L,v}\) tends to
the identity uniformly in \(v\) as \(L\downarrow1\). See
Figure~\ref{fig:axes} for the family on the boundary.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=stealth]
 \foreach \i/\angle/\lab in {0/0/1,1/45/\mathrm{i},2/90/{-1},
                              3/135/{-\mathrm{i}},4/180/1}{
   \begin{scope}[xshift={\i*2.7cm}]
     \begin{scope}[rotate=\angle]
       \draw[JGUgrey,semithick,fill=JGUgrey!7]
         (0,0) ellipse [x radius=.51cm,y radius=1.03cm];
       \draw[JGUgrey,densely dashed] (0,-1.03)--(0,1.03);
       \draw[JGUred,thick] (-.51,0)--(0,0);
       \draw[JGUred,very thick,->] (0,0)--(.51,0);
       \fill (0,0) circle (1.2pt);
     \end{scope}
     \node at (0,-1.34) {\(z=\lab\)};
   \end{scope}
 }
\end{tikzpicture}
\caption{The ellipses in \(B\)-coordinates as \(z\) runs once around
the boundary of the parameter disc. The arrow shows a continuous
choice of \(v\) along this traversal. After one circuit the arrow
has reversed and the short axis is unchanged. The squared direction
\(v^2=z\) has made one full turn.}
\label{fig:axes}
\end{figure}

For each \(i\) let \(H_i(z)\) be the event that in the full model
there is an open path from \(S_m\) satisfying
\[
 \begin{aligned}
 |P_z\pi(x)|&<2 &&\text{at every vertex},\\
 |P_z(\pi(x)-\pi(y))|&<2a &&\text{at every edge},\\
 |P_z\pi(y_{\mathrm{end}})-u_i|&<\alpha &&\text{at the endpoint}.
 \end{aligned}
\]
The set \(O_i=\{z:\PP(H_i(z))>1-\gamma\}\) is open in the disc.
Indeed a finite collection of paths witnesses the strict probability
bound. Their strict geometric inequalities persist nearby, while the
probability of at least one of them being open stays the same.

On \(X(P_z,a,m)\) the first exit has radius between \(1\) and \(1+a\).
Its radial projection is within \(\alpha_0\) of some \(u_i\), so the exit
is within \(a+\alpha_0<\alpha\) of \(u_i\). All the events \(H_i(z)\)
are increasing and involve only the finitely many bonds in the
preimage of the disc of radius two. Harris's inequality gives
\[
  \prod_{i=1}^q \PP(H_i(z)\setcomp)
       \le \PP\Big(\bigcap_{i=1}^q H_i(z)\setcomp\Big)
       \le \delta_0<\gamma^q .
\]
Thus the \(O_i\) cover the disc. On the boundary, an exit witnessing
\(Y\) has projected direction with absolute component perpendicular
to \(v\) at most \(1/10\). We can then restrict to indices with
\(|\det(u_i,v)|<1/5\). The same estimate for these indices has
\(2\delta_0<\gamma^q\) in place of \(\delta_0\), so at least one
of their \(O_i\) contains \(z\).

We claim that \(O_i\cap O_j\ne\varnothing\) for two directions with
\(|\det(u_i,u_j)|\ge1/2\). Otherwise, for each \(z\), the lines
spanned by the \(u_i\) with \(z\in O_i\) make pairwise angles less
than \(\pi/6\). Let \(\lambda_i(z)\) be the distance to
\(\mathbb D\setminus O_i\), or one if this complement is empty. Then
\[
                         f(z)=\sum_i\lambda_i(z)u_i^2
\]
is continuous and never zero. Indeed, the \(u_i^2\) of positive
weight make pairwise angles less than \(\pi/3\), hence have positive
scalar products. On the boundary one of the lines makes an angle
less than \(\arcsin(1/5)\) with the line spanned by \(v\), and hence
every such line makes an angle less than
\(\arcsin(1/5)+\pi/6<\pi/4\) with it. As \(v^2=z\),
\(\operatorname{Re}(f(z)\bar z)>0\) there. The straight line homotopy
to the identity avoids zero on the circle, giving winding number one.
But \(f(sz)\), \(1\ge s\ge0\), contracts this loop to a constant
without crossing zero, a contradiction.

\smallskip\noindent\emph{Connections from individual vertices.}
Fix \(z\in O_i\cap O_j\) as above, put \(P=P_z\) and choose \(A\)
taking \(u_i,u_j\) to \((1,1),(1,-1)\), respectively. By Cramer's
rule the two coefficients of any vector in the basis \(u_i,u_j\)
are bounded in absolute value by twice its Euclidean length. Thus
\(\|A\|_{2\to\infty}\le4\).

We verify Lemma~\ref{lem:corridor-test} for \(o\in D_0\), \(S=S_m\)
and \(\Phi=AP\) in \(G(P,2a)\). This graph has finite range by
invertibility, contains the skeleton and has jumps of size at most
\(8a\le\rho\). Every vertex of \(S_m\) lies within sup distance
\(h\) of \(o\). The paths in \(H_i(z),H_j(z)\) stay within
distance eight of \(o\) and have
endpoint errors less than \(4\alpha=\omega/4\). This proves
\eqref{eq:corridor-seed} since \(\gamma<\kappa\). By translation,
for every \(y\) and sign \(\tau\), \(S_m(y)\) reaches \(U_y^\tau\)
in \(N_y\) with probability greater than \(1-\gamma\).

Fix a tuple and signs as in~\eqref{eq:corridor-contacts}. Each
\(B_r^G(y_i)\) lies within distance \(d/3\) of \(y_i\) in the new
coordinates since \(\|\Phi\|_{2\to\infty}\le4\|B\|\).
Thus these balls are disjoint and each lies in \(N_{y_i}\).
Let \(\mathcal B_i\) denote the event that all internal skeleton edges of
the \(i\)-th ball are open, and \(Z_i\) the event that \(y_i\) fails
to reach its prescribed target in \(N_{y_i}\). On \(\mathcal B_i\), the
vertex is connected to its entire translated seed. Thus \(\mathcal B_i\cap Z_i\)
requires that the seed also fails to reach the target. This last
event is decreasing, so Harris's inequality gives
\(\PP(\mathcal B_i\cap Z_i)\le\gamma\PP(\mathcal B_i)\).
The number of events \(\mathcal B_i\) occurring has mean
\(s=\sum_i\PP(\mathcal B_i)\ge k\xi\) and variance at most \(s\) by
independence. By Chebyshev's and Markov's inequalities,
\[
 \PP\Big(\bigcap_i Z_i\Big)
 \le \PP\Big(\sum_i\ind_{\mathcal B_i}<s/2\Big)
    +\PP\Big(\sum_i\ind_{\mathcal B_i\cap Z_i}\ge s/2\Big)
 \le 4/s+2\gamma<\chi .
\]
This proves~\eqref{eq:corridor-contacts}. The two strict inequalities
give the conclusion and its persistence under pointwise convergence,
with the same \(P,\Phi\) and seed throughout.
\end{proof}
\section{Long bonds and exits from strips}\label{sec:strips}

We work under the cell hypotheses of Section~\ref{sec:cells}.
We shall prove the exit estimate~\eqref{eq:exit} in two stages at the
same cell cutoff \(D\). Up to cluster sizes a little above \(D^2\),
we use long bonds to produce many possible displacements of the
second ball in~\eqref{eq:bisect}. For larger clusters a single
displacement across a strip suffices.

We give two applications. The first concerns a fixed law with a lower
bound on \(T(s)\). In the second the law varies with \(j\), and we
write \(T_j(s)\) for its tail.

\begin{proposition}\label{prop:long}
Suppose there is percolation and \(T(s)\ge c/s\) for some \(c>0\)
and all sufficiently large \(s\). For every \(\delta>0\) there is
an integer \(m\) such that, for each \(0<a<1\), there are invertible
maps \(B\) of arbitrarily small norm with
\[
                \inf_{Q\in\mathcal Q}\PP(X(QB,a,m))\ge1-\delta .
\]
\end{proposition}

\begin{proposition}\label{prop:escape}
For every \(0<\eta<1\) there is a \(\lambda=\lambda(\eta)>0\) with
the following property. Consider a sequence of cell laws with common
data \(d_0,b_*,l_*,p_0\) and
\[
                   \inf_{s\ge1}\liminf_{j\to\infty}T_j(s)>0 .
\]
If for some fixed finite \(K\) and integers \(N_j\to\infty\),
\[
               \PP_j(\exists x\in K:|C_x|\ge N_j)\ge1-\lambda ,
\]
then for some fixed \(m\) and all sufficiently large \(j\),
\[
               \PP_j(\exists x\in S_m:|C_x|=\infty)\ge1-\eta .
\]
\end{proposition}

\subsection{Two estimates on a size interval}

Let \(K_0\) be a skeleton ball of integer radius \(r\ge l_*\) centred at a
vertex of \(D_0\). For each \(b\in\Z^2\) take as \(K_b\) its image
under a lift of translation by \(b\), using the identity at zero.
Thus \(D_b\subset K_b\). At finite cell cutoff \(b_*\le D<\infty\)
write \(C_x^D\) for the cluster of \(x\). For \(S\subseteq V\) put
\[
 u_n^D(S)=\inf_{b\in\Z^2}
    \PP\big(\exists x\in K_b:
            |C_x^D|\ge n\ \text{or}\ C_x^D\cap S\setcomp\ne\varnothing\big).
\]
When \(S\) is a strip, it stays fixed as the centre of the ball varies.
For \(S=V\) the probabilities are independent of \(b\) and we abbreviate
\(u_n^D(V)\) to \(u_n^D\).

Throughout this section set
\[
 \eps=1/200,\qquad d=(1-2^{-\eps})^3,\qquad a_0=\log(2/d).
\]
Unless indicated otherwise, constants \(C\) may vary from line to
line and depend only on \(d_0,b_*,l_*,p_0\) and \(r\).

\begin{lemma}\label{lem:stripinterval}
The following bounds hold for all sufficiently large \(n\), uniformly
in the root \(x\) and the cutoff \(D\).
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*),nosep]
\item If \(u_n^D\ge1-d/2\) and, for \(\ell=\lfloor n^{1/2-\eps}\rfloor\),
\begin{equation}\label{eq:striptail}
                 T(4\ell)-T(D)\ge\tfrac12(4\ell)^{-3/2},
\end{equation}
then
\begin{equation}\label{eq:stripmass}
             \PP(n\le |C_x^D|<2n)\le C n^{-\eps/4}.
\end{equation}
\item For a unit vector \(v\) and \(R\ge1\) let
\(S=\{y:|v\cdot\pi(y)|<R\}\). If \(u_n^D(S)\ge1-d/2\), then
\begin{equation}\label{eq:stripconfined}
  \PP(n\le |C_x^D|<2n,\ C_x^D\subset S)
                      \le C R^{1+\eps}n^{-1/2+\eps/4}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Use the construction of Section~\ref{sec:comparison} with roots \(x,t\)
and \(W_0=S\setcomp\), taking \(S=V\) in part~\textup{(i)}. We keep
all the original cutoff bonds, including those meeting \(S\setcomp\).
Write \(X,Y\) for the clusters of \(x,t\) and
\(E=\{X\ne Y,\ |X|\ge n\}\). By~\eqref{eq:terminalmiss} with
\(\delta=d\), \(\PP(Y\cap K_b=\varnothing)\le d\) for every \(b\).
On \(E\), \(X=C_x^D\) is almost surely finite and contained in \(S\).
Conversely, given the cutoff bonds, on
\(\{n\le |C_x^D|<2n,\ C_x^D\subset S\}\) the conditional probability
of \(E\) is at least \(e^{-2a_0}\) by~\eqref{eq:markprob}.

\smallskip\noindent\emph{Summing over the first ball.}
Let
\[
 \begin{split}
 \psi(b,c)&=\PP(E,\ X\cap K_b\ne\varnothing,\ Y\cap K_c\ne\varnothing),\\
 F(z)&=\sum_{b\in\Z^2}\psi(b,b+z),\qquad
 A(X)=\{b\in\Z^2:X\cap K_b\ne\varnothing\}.
 \end{split}
\]
On \(E\) we have \(|X|/d_0\le |A(X)|\le C|X|\), since \(K_b\)
contains \(D_b\) and all its cell indices are within sup distance
\(rb_*\) of \(b\). Thus \(F\) is finite by~\eqref{eq:marktail}.
Using the intermediate ball \(K_{b+z}\) in~\eqref{eq:bisect} and
summing over \(b\) gives
\begin{equation}\label{eq:displacements}
                  F(z+w)\le 2^\eps\big(F(z)+F(w)\big).
\end{equation}
This only reindexes the sum, leaving the root and the strip fixed.
Similarly, summing~\eqref{eq:second} with the two sets \(K_b,K_{b+z}\)
and the requirement \(X\cap K_b\ne\varnothing\) gives
\begin{equation}\label{eq:displacementhit}
 2^{-\eps}\EE[|A(X)|\ind_E]
 \le \EE\big[|A(X)\cap(A(X)-z)|\ind_E\big]+F(z).
\end{equation}

Put \(M=\lfloor n^{1+\eps/2}\rfloor\). If \(\|w\|_\infty\le1\), the
ball of radius \(r+l_*\) about the centre of \(K_b\) contains both
\(K_b\) and \(K_{b+w}\). Hence on \(E\) each contribution to \(F(w)\)
requires a mixed ball, with distinct centres for distinct \(b\).
Integrating~\eqref{eq:mixed} for \(|X|\le M\), and using
\(|A(X)|\le C|X|\) and~\eqref{eq:marktail} for larger sizes, gives
\[
            F(w)\le C\sqrt M + C n e^{-a_0M/(2n)}\le C\sqrt M .
\]
Write \(z\ne0\) as a sum of \(\|z\|_\infty\) such steps, padding with
zero steps to the next power of two. Each bisection in
\eqref{eq:displacements} costs a factor \(2^\eps\), so
\begin{equation}\label{eq:shortsteps}
                  F(z)\le C(1+\|z\|_\infty)^{1+\eps}\sqrt M .
\end{equation}

\smallskip\noindent\emph{The strip.}
For part~\textup{(ii)} choose \(z\) by rounding
\((3R+4rb_*+2)v\) coordinatewise. Then \(\|z\|_\infty\le CR\)
and \(v\cdot z>2R+2\sqrt2 rb_*\). On \(E\), if \(X\) meets \(K_b\),
the entire ball \(K_{b+z}\) lies outside \(S\) and belongs to \(Y\).
Hence
\[
        (n/d_0)\PP(E)\le\EE[|A(X)|\ind_E]=F(z)
                       \le C R^{1+\eps}\sqrt M .
\]
This gives~\eqref{eq:stripconfined} by the conditional lower bound
on the probability of \(E\).

\smallskip\noindent\emph{Finding a long displacement.}
For part~\textup{(i)} take \(S=V\). The interaction with exterior
clusters in~\cite[Section~3]{midballs} is a sum of retained rates.
Here we weight the pairs between \(X\) and \(Y\) by their opening
probabilities. Recall the weights \(t_z\) of Section~\ref{sec:cells}
and put
\[
  T'=\sum_{4\ell<\|z\|_\infty\le D} t_z=T(4\ell)-T(D).
\]
By~\eqref{eq:striptail}, \(D>4\ell\).
Apply Lemma~\ref{lem:weighted} to the bonds with
\(4\ell<\|\pi(u)-\pi(y)\|_\infty\le D\). Their opening probabilities
sum to at most \(T'\) at each vertex. Thus the weight \(Z_p\) of
these bonds between \(X\) and \(Y\) satisfies
\begin{equation}\label{eq:stripweights}
             \EE[Z_p\ind_E]\le 2\sqrt{MT'}+CT'n e^{-a_0M/(2n)} .
\end{equation}

Fix \(b,z\) and endpoints \(u\in D_b,\ y\in D_{b+z}\). We claim
\begin{equation}\label{eq:stripforcing}
 \psi(b,b+z)\le C\big(\psi(b,b)+\psi(b+z,b+z)+\PP(E,\ u\in X,\ y\in Y)\big).
\end{equation}
On the event on the left, either \(K_b\) is mixed or it misses \(Y\).
In the latter case open all its internal skeleton edges. This brings
\(u\) into \(X\) without joining \(X\) to \(Y\), so \(E\) persists.
Now \(K_{b+z}\) still meets \(Y\). Test whether it is mixed in this
\emph{modified} configuration. If it is not, opening its internal
skeleton edges brings \(y\) into \(Y\) while preserving \(E\) and
\(u\in X\). Under the original product law, opening a fixed set of
edges gives the law conditioned on those edges being open. Apply
this first to the internal skeleton edges of \(K_b\) and then to
the union of the two sets of internal skeleton edges. Both conditioning
events have probabilities bounded below in terms of \(r\), the degree
bound and \(p_0\), proving~\eqref{eq:stripforcing}.

Multiply~\eqref{eq:stripforcing} by \(p(u,y)\) and sum over endpoints,
then over \(b\) and all \(z\) in the sum for \(T'\). For each \(b,z\)
the sum of the weights over the two cells is \(t_z\). Each crossing
bond is counted only in the orientation from \(X\) to \(Y\). Thus
\[
        \sum_{4\ell<\|z\|_\infty\le D}t_z F(z)
            \le C\big(T'F(0)+\EE[Z_p\ind_E]\big).
\]
Divide by \(T'\) and use~\eqref{eq:stripweights} and~\eqref{eq:striptail}
to find \(z_*\) with \(4\ell<\|z_*\|_\infty\le D\) such that
\begin{equation}\label{eq:longstep}
       F(z_*)\le C\sqrt M\big(1+(T')^{-1/2}\big)
                         \le C\sqrt M\,\ell^{3/4}.
\end{equation}
In particular no upper bound on the row sums enters the constant.

\smallskip\noindent\emph{Counting translates.}
Put \(J_*=\lceil n^{3\eps}\rceil\) and
\[
        \mathcal L=\{w+jz_*:w\in\Z^2,\ \|w\|_\infty\le\ell,\
                                      0\le j<J_*,\ j\in\Z\}.
\]
Since \(\|z_*\|_\infty>4\ell\), the squares are disjoint and
\(|\mathcal L|\ge c_1 n^{1+\eps}\) for an absolute \(c_1>0\).
Apply the bisection argument to \(j\) copies of \(z_*\) using
\eqref{eq:longstep}, then use~\eqref{eq:displacements} once to
add the displacement \(w\) estimated in~\eqref{eq:shortsteps}. This gives
\[
 \max_{z\in\mathcal L}F(z)
       \le C\sqrt M\big(\ell^{1+\eps}
                     +J_*^{1+\eps}\ell^{3/4}\big)
       \le C n^{1-\eps/4}.
\]
Indeed both \((1/2-\eps)(1+\eps)\) and
\(3\eps(1+\eps)+3(1/2-\eps)/4\) are at most \(1/2-\eps/2\).

Average~\eqref{eq:displacementhit} over \(\mathcal L\).
On \(E\) with \(|X|\le M\), for each \(b\in A(X)\) the fraction of
displacements taking \(b\) back into \(A(X)\) is at most
\(CM/|\mathcal L|\le1/4\) for large \(n\). For larger sizes use
\eqref{eq:marktail}. It follows that
\[
 (2^{-\eps}-1/4)\EE[|A(X)|\ind_E]
                  \le C n e^{-a_0M/(2n)}+C n^{1-\eps/4}.
\]
Now use \(|A(X)|\ge n/d_0\) on \(E\) and the conditional lower
bound on the probability of \(E\) to obtain~\eqref{eq:stripmass}.
\end{proof}

\subsection{Passing from large clusters to strip exits}

As in~\cite[Proposition~4.1]{midballs}, we sum the probabilities of
successive size intervals over the vertices of a fixed ball. We change
from the first to the second estimate of Lemma~\ref{lem:stripinterval}
at a size slightly larger than \(D^2\), keeping the law and the cutoff
fixed throughout.

\begin{lemma}\label{lem:stripiteration}
Fix \(0<\lambda\le d/16\) and an integer \(s_1\ge1\). There is
an integer \(N\ge2\), depending only on \(d_0,b_*,l_*,p_0,r,\lambda,s_1\),
with the following property. For every \(0<a<1\) and all sufficiently
large \(D\), suppose that
\begin{equation}\label{eq:stripstart}
  u_N^D\ge1-3\lambda,\qquad
  T(s)-T(D)\ge\tfrac12s^{-3/2}
           \quad(s_1\le s\le D/2,\ s\in\Z).
\end{equation}
Then for \(R=\sqrt2 D/a\) and every unit vector \(v\),
\begin{equation}\label{eq:striparm}
 \PP\big(K_0\leftrightarrow\{y:|v\cdot\pi(y)|\ge R\}
                     \text{ at cutoff }D\big)\ge 1-5\lambda .
\end{equation}
The threshold on \(D\) may in addition depend on \(a\).
\end{lemma}

\begin{proof}
Let \(k\) be a common upper bound on \(|K_b|\). Choose \(N\) above
the threshold of Lemma~\ref{lem:stripinterval} so that
\(4\lfloor N^{1/2-\eps}\rfloor\ge s_1\) and, with the constant
of~\eqref{eq:stripmass},
\[
                k C\sum_{j\ge0}(2^jN)^{-\eps/4}<\lambda .
\]
Let \(n_D\) be the least \(2^jN\), \(j\ge0\), with
\(2^jN\ge D^{2+7\eps/2}\). Then \(n_D<2D^{2+7\eps/2}\) for large
\(D\). For \(N\le n\le n_D\) we have
\(4\lfloor n^{1/2-\eps}\rfloor\le D/2\) for large \(D\), since
\[
             (2+7\eps/2)(1/2-\eps)=1-\eps/4-7\eps^2/2<1 .
\]
Thus~\eqref{eq:stripstart} supplies~\eqref{eq:striptail} throughout.
As long as \(u_n^D\ge1-d/2\), a union bound over the ball
in~\eqref{eq:stripmass} gives
\(u_n^D-u_{2n}^D\le k C n^{-\eps/4}\).
Since \(1-4\lambda\ge1-d/2\), the choice of \(N\) gives
\(u_n^D>1-4\lambda\) by induction over \(n=2^jN\) up to \(n_D\).

Now fix \(v\) and put \(S=\{y:|v\cdot\pi(y)|<R\}\). We have
\(u_{n_D}^D(S)\ge u_{n_D}^D\). At each centre the event defining
\(u_n^D(S)\) can cease to hold at \(2n\) only if the ball meets a
cluster of size in \([n,2n)\) confined to \(S\).
Applying~\eqref{eq:stripconfined} before taking the infimum gives
\[
      u_n^D(S)-u_{2n}^D(S)
           \le k C R^{1+\eps}n^{-1/2+\eps/4}
           \qquad\text{if }u_n^D(S)\ge1-d/2 .
\]
Summed over \(n=2^j n_D\), \(j\ge0\), the right hand sides are at most
\(C(a)D^{1+\eps}n_D^{-1/2+\eps/4}=o(1)\), since
\[
        (2+7\eps/2)(1/2-\eps/4)=1+5\eps/4-7\eps^2/8>1+\eps .
\]
Take \(D\) large enough for the sum to be below \(\lambda\).
Thus \(u_{2^j n_D}^D(S)>1-5\lambda\ge1-d/2\) at every step.
Taking the decreasing limit at the fixed centre zero, we find that
with probability at least \(1-5\lambda\) the finite ball \(K_0\)
meets a cluster that leaves \(S\) or is infinite. By
Lemma~\ref{lem:stripescape} every infinite cluster leaves \(S\)
almost surely. This proves~\eqref{eq:striparm}.
\end{proof}

If \(K_0\subset S_m\) and \(B=R^{-1}\mathrm{Id}\), then for every
\(Q\in\mathcal Q\) the graph \(G(QB,a)\) retains all the cutoff
bonds, since their Euclidean displacements are at most \(\sqrt2 D\).
Choose a unit eigenvector \(v\) of \(Q\) with eigenvalue one.
Then \(|v\cdot\pi(y)|\ge R\) implies \(|QB\pi(y)|\ge1\).
Consequently~\eqref{eq:striparm} gives
\begin{equation}\label{eq:stripellipse}
              \inf_{Q\in\mathcal Q}\PP(X(QB,a,m))\ge1-5\lambda .
\end{equation}
Here we used~\eqref{eq:striparm} separately for each direction.

\begin{proof}[Proof of Proposition~\ref{prop:long}]
Choose \(0<\lambda\le\min(d/16,\delta/5)\). Since an infinite
cluster exists almost surely, we may choose \(r\ge l_*\) so that
\(K_0\) meets one with probability greater than \(1-\lambda\).
Fix \(m\) with \(K_0\subset S_m\).

For all integers \(s\ge s_1\), with \(s_1\) sufficiently large,
\(g(s)=T(s)-s^{-3/2}>0\) by hypothesis. By summability \(g(s)\to0\).
There are arbitrarily large integers \(D\) such that \(g(D)\le g(s)\)
for \(s_1\le s\le D\). For each such \(D\),
\[
        T(s)-T(D)\ge s^{-3/2}-D^{-3/2}\ge\tfrac12s^{-3/2}
                        \qquad(s_1\le s\le D/2,\ s\in\Z).
\]
For \(N\) from Lemma~\ref{lem:stripiteration} the first condition
in~\eqref{eq:stripstart} holds for all large \(D\). Indeed, whenever
\(K_0\) meets an infinite cluster, it meets an open tree of \(N\)
vertices retained at every sufficiently large cutoff. For each fixed
\(a\) we now obtain~\eqref{eq:stripellipse} along these cutoffs with
\(\|B\|=a/(\sqrt2 D)\to0\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:escape}]
Take \(\delta_0=\delta_0(\eta)\) from Proposition~\ref{prop:exit}
and put \(\lambda=\min(d/16,\delta_0/5)\). Given \(K\), choose a
common radius \(r\ge l_*\) large enough for \(K_0\) to contain \(K\) in
every skeleton. This is possible since the distance between \(x,y\)
is at most \(l_*(1+\|\pi(x)-\pi(y)\|_\infty)\) in each skeleton.
The bound on skeleton displacements gives a common \(m\) with
\(K_0\subset S_m\). Fix \(a\in(0,1)\) small enough for
Proposition~\ref{prop:exit} with this seed.

Choose \(c>0\) such that \(\liminf_j T_j(s)>c\) for every fixed
integer \(s\ge1\), and choose an integer \(s_1\ge1\) with \(s_1^{-3/2}<c\).
For each \(j\) choose a finite preliminary cutoff \(H_j\ge j+b_*\)
so that \(T_j(H_j)<1/j\) and the probability that \(K\) meets a
cluster of size at least \(N_j\) decreases by at most \(\lambda\).
This uses summability and finite open trees separately for each \(j\). Write
\(\widetilde T_j\) for the tail at this cutoff and put
\[
 D_j=\min\{s\in\Z:s\ge s_1,\ \widetilde T_j(s)<s^{-3/2}\}.
\]
For all large \(j\) we have \(D_j\le H_j\). Also \(D_j\to\infty\),
since eventually the strict inequality fails on each fixed finite
interval starting at \(s_1\). For integers \(s_1\le s\le D_j/2\),
\[
  T_j(s)-T_j(D_j)=\widetilde T_j(s)-\widetilde T_j(D_j)
                   \ge s^{-3/2}-D_j^{-3/2}\ge\tfrac12s^{-3/2}.
\]

Take \(N\) from Lemma~\ref{lem:stripiteration} and let \(k\) be a
common upper bound on the ball sizes. For large \(j\) we have \(N_j\ge N\).
Condition on the configuration at \(D_j\).
If \(K_0\) misses all clusters of size at least \(N\), the union of
its clusters has at most \(kN\) vertices. For \(K\subseteq K_0\) to
meet a cluster of size at least \(N_j\) at \(H_j\), an additional
open bond must then touch this union. The additional bonds are
independent of the conditioning and their opening probabilities
sum to at most \(kN\widetilde T_j(D_j)\), since each vertex contributes
at most the sum for its cell. Thus in law \(j\),
\[
             u_N^{D_j}\ge1-2\lambda-kN D_j^{-3/2}\ge1-3\lambda
\]
for all large \(j\). The thresholds in Lemma~\ref{lem:stripiteration}
are uniform in this sequence. Applying it at \(D_j\) gives
\eqref{eq:stripellipse} with \(B=a(\sqrt2 D_j)^{-1}\mathrm{Id}\).
Since \(5\lambda\le\delta_0\), Proposition~\ref{prop:exit} gives
the assertion for all sufficiently large \(j\).
\end{proof}
\section{Choosing the shape of the cutoff}\label{sec:shells}
For the remaining displacement tails we prove the same exit estimate
as in Proposition~\ref{prop:long}. Here we first choose an elliptical
cutoff and then vary its shape using the maps in $\mathcal Q$.

\begin{proposition}\label{prop:short}
Under the cell hypotheses of Section~\ref{sec:cells}, suppose that
there is percolation and $\liminf_{s\to\infty}sT(s)=0$. For every
$\delta>0$ there is an integer $m\ge1$ such that for each $0<a<1$
there are invertible matrices $B$ of arbitrarily small operator norm
with
\[
               \inf_{Q\in\mathcal Q}\PP\big(X(QB,a,m)\big)
                         \ge 1-\delta .
\]
\end{proposition}

Consider two concentric homothetic ellipses. We add to the inner
cutoff the bonds with displacements in the shell between the ellipses.
If the shell accounts for a fixed fraction of the probability mass
omitted at the inner cutoff, we shall show that a vertex of the
infinite cluster is unlikely to remain in a cluster of bounded
rescaled diameter. We then choose the ellipse to obtain this condition
for a family of shells.

\subsection{Uniqueness and an averaging lemma}

\begin{lemma}\label{lem:cellunique}
Under the cell hypotheses of Section~\ref{sec:cells}, if there is
percolation then almost surely there is a unique infinite cluster.
Writing $I_x=\ind_{\{|C_x|=\infty\}}$ and $\theta_x=\EE I_x$, we
have $\inf_x\theta_x>0$.
\end{lemma}

\begin{proof}
By countability some vertex belongs to an infinite cluster with
positive probability. Opening a finite skeleton path gives the same
conclusion at every vertex, so it suffices to take the minimum over
$D_0$.

We give a boundary count in the spirit of Burton and
Keane~\cite{burtonkeane} and Gandolfi, Keane and Newman~\cite{gkn}.
The number of infinite clusters is almost surely constant. Indeed
an event invariant under the lifts can be approximated in probability
by a finite bond event. The latter is independent of a distant
translate, so the invariant event has probability equal to its square.
If the number is finite and greater than one, some finite connected
skeleton set meets two such clusters with positive probability.
Opening a spanning tree of the set reduces their number, contradicting
constancy since the modified law is the original law conditioned on
these bonds being open.

Suppose there are infinitely many infinite clusters. Some fixed
finite connected skeleton set $F$ meets three of them with positive
probability. Open a spanning tree of $F$ as before. Thus with positive
probability $F$ is internally connected and its deletion from its
cluster leaves at least three infinite components. Indeed local
finiteness ensures that each of the three original clusters leaves an infinite
component, and the added edges all lie in $F$. Call such a set an
encounter set.

In the cells indexed by $Q_N=[-N,N]^2\cap\Z^2$ place at least
$cN^2$ disjoint translates of $F$ for large $N$, using lifts of
translations on a grid of spacing larger than the cell diameter
of $F$. Their expected number of encounter sets is at least
$c'N^2$ for some $c'>0$.

Keep the open graph inside these cells and attach a distinct leaf
for each outgoing open bond at its inner endpoint. Contract each
of the chosen translates that is an encounter set. Deleting any one
contracted vertex separates at least three branches containing leaves.
Indeed, follow paths from its set into the three infinite components
up to their first exits. Contracting the other disjoint internally
connected sets cannot join these components. In each connected
component take a spanning tree and prune it to the minimal subtree
joining the attached leaves, discarding components with fewer than
two such leaves. Every contracted vertex has degree at least three
in the resulting forest. Hence their number is at most the number
of attached leaves, by summing degrees. But the expected number of
these leaves divided by $|Q_N|$ is
\[
  \sum_{z\in\Z^2}t_z\,\frac{|Q_N\setminus(Q_N-z)|}{|Q_N|}
                  \longrightarrow 0
\]
by summability and convergence for each fixed $z$. This is a
contradiction.
\end{proof}

We next compare a bounded random vector at one endpoint of a distant
pair with the event that the other endpoint belongs to the infinite
cluster. We need the same vector in both orders of the endpoints.

\begin{lemma}\label{lem:shellmix}
Assume the cell law percolates. Let $f_n(x)$ be uniformly bounded
measurable $\R^k$-valued functions of the configuration, equivariant
under every lift. Suppose almost surely that $f_n(x)\to0$ on finite
clusters and $f_n(x)-f_n(y)\to0$ for all $x,y$ in the infinite
cluster. For any sequence $r_n\to\infty$ there are vectors $v_n$
such that
\begin{equation}\label{eq:shellmix}
 \EE f_n(x)=\theta_x v_n+o(1),\qquad
 \EE[f_n(x)I_y]=\theta_x\theta_y v_n+o(1)
\end{equation}
uniformly in $x$ and, for the second assertion, in $y$ with
$|\pi(y)-\pi(x)|\ge r_n$.
\end{lemma}

\begin{proof}
Fix an enumeration of $V$ and let $v_*$ be the first vertex of the
unique infinite cluster. Set $U_n=f_n(v_*)$ and $v_n=\EE U_n$.
By equivariance we may first translate $x$ into $D_0$. There
$f_n(x)-I_x U_n\to0$ in $L^1$ uniformly by bounded convergence.
For every fixed lift $g$ we also have
$\EE|U_n(g\omega)-U_n(\omega)|\to0$, where $g\omega$ denotes
relabelling the bonds by $g$. Indeed $g^{-1}v_*(g\omega)$ and
$v_*(\omega)$ belong to the same infinite cluster of $\omega$.

For $\eps>0$ approximate each $I_z$ in $L^1$ within $\eps$ by an
indicator determined by bonds inside a fixed cell radius $r$ of $z$.
This can be done first for the finitely many vertices of $D_0$ using
cylinder events and then for all $z$ by translation.
For each integer $h\ge1$ choose lifts $g_1,\ldots,g_h$ with translation
vectors at pairwise distances greater than $2r$. By invariance of the
law and the preceding estimate,
\[
       \EE[U_n I_x I_y]
          =\EE\bigg[U_n\,\frac1h\sum_{i=1}^h I_{g_i x} I_{g_i y}\bigg]+o(1).
\]
The error is uniform in $x,y$. Since
$|\pi(y)-\pi(x)|\ge r_n\to\infty$, for large $n$ all $2h$ windows are
disjoint. The average of the products of the approximating indicators
therefore has variance at most $1/h$. Its mean differs from
$\theta_x\theta_y$ by at most $2\eps$. Returning to the original
indicators adds at most $2\eps$ to the $L^1$ error. Thus the average
inside the expectation differs from $\theta_x\theta_y$ in $L^1$
by at most $h^{-1/2}+4\eps$. Use boundedness of $U_n$ and let first
$n$, then $h$ tend to infinity and $\eps\downarrow0$. This gives the
second assertion of \eqref{eq:shellmix}. Omitting the factors involving
$y$ gives the first one.
\end{proof}

\subsection{Bonds in a shell}

With the displacement weights $t_z$ of Section~\ref{sec:cells}, let
$\nu=\sum_{z\in\Z^2}t_z\delta_z$ be the corresponding finite measure
on $\R^2$, where $\delta_z$ is the unit mass at $z$. Let $P_n$ be
invertible linear maps with $\|P_n\|\to0$ and write
\[
   d_n(x,y)=|P_n(\pi(y)-\pi(x))|.
\]
Fix $0<c<1$. On the same configuration write $C_n^-(x)$ and $C_n(x)$
for the clusters at cutoffs $d_n\le c$ and $d_n\le1$, respectively.
We use $\operatorname{diam}_n$ for diameter measured by $d_n$. Put
\[
   T_n=\nu\{z:|P_nz|>c\},\qquad
   \tau_n=\nu\{z:c<|P_nz|\le1\}.
\]

\begin{lemma}\label{lem:shell}
Suppose the cell law percolates and $\tau_n\ge\gamma T_n>0$ for some
fixed $\gamma>0$ and every $n$. Then for every fixed $L>0$,
\[
     \sup_{x\in V}\PP\big(I_x=1,\ \operatorname{diam}_n C_n(x)
                                   \le L\big)\longrightarrow0 .
\]
\end{lemma}

\begin{proof}
All estimates for a single vertex that are invariant under the lifts
are uniform, since we may translate that vertex into $D_0$.

\smallskip\noindent\emph{The inner cutoff.}
By summability $T_n\to0$, and eventually all bonds omitted at the
inner cutoff have probability at most $1/2$. Indeed there are only
finitely many displacements with a larger probability. For each fixed
integer $N$, the probability of $I_x=1$ and $|C_n^-(x)|<N$ tends to
zero, since every finite open path is eventually retained. For fixed
$K>0$, given the inner graph on the event
$N\le |C_n^-(x)|\le K/T_n$, the conditional probability that no
omitted open bond leaves this cluster is at least $e^{-2K}$ for all
large $n$. Here we used $1-p\ge e^{-2p}$ for $p\le1/2$ and the
bound $T_n$ on each omitted row sum, passing to the limit over finite
sets of omitted bonds. Hence
\[
 \PP\big(N\le |C_n^-(x)|\le K/T_n\big)
                  \le e^{2K}\PP\big(N\le |C_x|<\infty\big).
\]
Letting first $n$ and then $N$ tend to infinity shows that
$\PP(I_x=1,\,|C_n^-(x)|\le K/T_n)\to0$. This convergence is uniform in $x$ by the lifts.
Choose strictly increasing $n_j$ such that the probability for
$K=j$ is at most $1/j$ for all $n\ge n_j$. Set $K_n=j$ for
$n_j\le n<n_{j+1}$ and $m=m_n=\lceil K_n/T_n\rceil$.
Then $mT_n\to\infty$ and
\begin{equation}\label{eq:shellshort}
    B_x=\ind_{\{|C_n^-(x)|\ge m\}},\qquad
                      \sup_x\EE|B_x-I_x|=o(1).
\end{equation}
Indeed the error on $I_x=0$ is bounded by the finite cluster size
tail at $m$.

\smallskip\noindent\emph{Comparison by colouring.}
We adapt the two conditioning orders used in the proof of
Lemma~3.1 of~\cite{midballs}. There the last sprinkling provides the
independent bonds to the red components. Here we use the bonds of
the shell, which have yet to be examined at the inner cutoff. Write
\[
 j_n(x,y)=p(x,y)\ind_{\{c<d_n(x,y)\le1\}},\qquad
 H(F)=\sum_{x\in F,\,y\notin F}j_n(x,y)B_y
\]
for finite $F\subset V$. For every $\eps>0$ we claim that
\begin{equation}\label{eq:shellcolour}
 \sup_x\PP\big(m\le |C_n(x)|<\infty,\,
      H(C_n(x))\ge\eps T_n|C_n(x)|\big)=o(1).
\end{equation}
Colour each inner component of size at least $m$ red or blue by
an independent fair coin, independently of the bonds. This includes
infinite components, for instance by using the coin of the first vertex
in a fixed enumeration. Write $U$ for the union of the red components.
Figure~\ref{fig:colouring} shows which bonds are known in each
order of conditioning.

Put $C=C_n(x)$ and $s=|C|$. Let $\mathcal E$ be the event that
$m\le s<\infty$, $C\cap U=\varnothing$ and the sum of the shell
probabilities from $C$ to $U$ is at least $\eps T_n s/2$.
Conditional on both graphs, on the event in~\eqref{eq:shellcolour}
at most $s/m$ inner components of $C$ must be coloured blue.
Independently, by symmetry of the exterior colours, at least half
of $H(C)$ comes from red targets with probability at least $1/2$.
Thus the probability in~\eqref{eq:shellcolour} at $x$ is at most
$\EE[2^{1+s/m}\ind_{\mathcal E}]$, with the integrand defined as zero off $\mathcal E$.

Now reveal the inner graph, the colours and the shell bonds inside
$U\setcomp$. If $x\notin U$, its cluster there is determined and
must equal $C$ on $\mathcal E$. For a revealed cluster of size $m\le s<\infty$
with the required sum to $U$, all the corresponding shell bonds to
$U$ must be closed. These bonds are still independent with their
original probabilities. Hence
\[
  \EE[2^{1+s/m}\ind_{\mathcal E}]
    \le\sup_{s\ge m}2^{1+s/m}\exp(-\eps T_n s/2)
    =4\exp(-\eps T_n m/2)=o(1),
\]
where the equality holds for all large $n$ since $mT_n\to\infty$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,
    bluepart/.style={circle,draw=JGUblue,thick,fill=JGUblue!10,
                     minimum size=6.5mm,inner sep=0pt},
    redpart/.style={rectangle,draw=JGUred,thick,fill=JGUred!9,
                    minimum size=6mm,inner sep=0pt},
    closedbond/.style={draw=JGUgrey,semithick},
    pending/.style={draw=JGUred,dashed,semithick}]
 \foreach \offset/\second in {0/0,7/1}{
   \begin{scope}[xshift=\offset cm]
     \fill[JGUgrey!16,rounded corners=10pt] (0,.05) rectangle (3.15,2.55);
     \node[bluepart] (root) at (.68,1.3) {\(x\)};
     \node[bluepart] (inner) at (2.43,1.95) {};
     \node[circle,draw=JGUgrey,fill=white,inner sep=0pt,minimum size=3mm]
       (smallpart) at (2.43,.65) {};
     \node[redpart] (upper) at (5.55,2.34) {};
     \node[bluepart] (middle) at (5.55,1.30) {};
     \node[redpart] (lower) at (5.55,.26) {};
     \draw[thick] (inner)--(root)--(smallpart);
     \draw[closedbond] (inner)--(middle)
       node[midway,sloped,inner sep=.3pt,fill=white] {\(\times\)};
     \ifnum\second=0
       \draw[closedbond] (inner)--(upper)
         node[midway,sloped,inner sep=.3pt,fill=white] {\(\times\)};
       \draw[closedbond] (smallpart)--(lower)
         node[midway,sloped,inner sep=.3pt,fill=white] {\(\times\)};
       \node at (2.93,-.42) {The outer cluster \(C\)};
     \else
       \draw[pending] (inner)--(upper)
         node[midway,inner sep=1pt,fill=white,text=black] {?};
       \draw[pending] (smallpart)--(lower)
         node[midway,inner sep=1pt,fill=white,text=black] {?};
       \node at (2.93,-.42) {The cluster of \(x\) in \(U\setcomp\)};
     \fi
   \end{scope}
 }
\end{tikzpicture}
\caption{The two orders of conditioning. Large circles and squares
represent blue and red inner components, respectively. The small
circle is uncoloured. Lines represent shell bonds, with a cross for
a closed bond. On the right the dashed bonds to \(U\) are still
unexamined. On \(\mathcal E\) they must all be closed, so the two shaded
clusters coincide.}
\label{fig:colouring}
\end{figure}

\smallskip\noindent\emph{The exterior contribution.}
Mark the vertices of large clusters which have stayed within
bounded diameter at the outer cutoff, writing
\[
          A_x=\ind_{\{|C_n(x)|\ge m,\,
                         \operatorname{diam}_n C_n(x)\le L\}} .
\]
Such clusters are finite by invertibility of $P_n$. We deduce that
\begin{equation}\label{eq:shellexterior}
 \sum_{x\in D_0,\,y\in V}j_n(x,y)
   \EE\big[A_x I_y\ind_{\{y\notin C_n(x)\}}\big]=o(T_n).
\end{equation}
First use $B_y$ in place of $I_y$. Let each marked $x$ send the sum
of $j_n(x,y)B_y$ over $y\notin C_n(x)$ equally divided among the
vertices of $C_n(x)$. The expected total sent from $D_0$ equals the
expected total received there, since the expected amounts between
cells depend only on their displacement. Each marked $x$ receives
$H(C_n(x))/|C_n(x)|$, which is at most $T_n$ and exceeds $\eps T_n$
with probability $o(1)$ by \eqref{eq:shellcolour}. Letting
$\eps\downarrow0$ gives the bound with $B_y$. Replacing $B_y$ by
$I_y$ changes the sum by at most $\tau_n\sup_y\EE|I_y-B_y|$ by
\eqref{eq:shellshort}.

\smallskip\noindent\emph{Displacements inside a marked cluster.}
For a finite nonempty set $F$ let $\bar\pi(F)$ be the mean of
$\pi(x)$ over $x\in F$. Define
\[
 f_n(x)=
 \begin{cases}
 \big(1,P_n(\pi(x)-\bar\pi(C_n(x)))\big),& A_x=1,\\
 0,& A_x=0 .
 \end{cases}
\]
The field is bounded in norm by $1+L$. Its first coordinate records
the mark, and the difference of the last two coordinates at two vertices of
the same marked cluster gives their transformed displacement.

The field $f_n$ is equivariant under the lifts. On a finite full
cluster it eventually vanishes as $m\to\infty$. Any two vertices
of the infinite cluster are eventually connected by a fixed open
path in the outer cutoff. Their marks then agree, and the difference
of their vectors is bounded in norm by their transformed distance,
which tends to zero. This holds simultaneously for all pairs by
countability. Thus Lemma~\ref{lem:shellmix} applies with
$r_n=c/\|P_n\|$, since $d_n(x,y)>c$ implies
$|\pi(y)-\pi(x)|>r_n$.

\smallskip\noindent\emph{Conclusion of the shell estimate.}
Suppose the lemma fails. By \eqref{eq:shellshort} and inclusion of the
inner graph, along a subsequence $\EE A_x$ stays bounded away from
zero at some $x\in D_0$. By \eqref{eq:shellmix} so does the first
coordinate of $v_n$.
Put $D_{xy}=A_x\ind_{\{y\in C_n(x)\}}$. Since the mark is constant
on each cluster, $D_{xy}=D_{yx}$. We have
\begin{equation}\label{eq:shellreplace}
  \sum_{x\in D_0,\,y\in V} j_n(x,y)\EE|D_{xy}-A_xI_y|=o(T_n).
\end{equation}
The exterior part is \eqref{eq:shellexterior}. If $y\in C_n(x)$,
then $I_y=I_x$, so an error requires $m\le |C_x|<\infty$.
The probability of this event is $o(1)$ uniformly in $x$.
The same estimate holds with $A_y I_x$ by reversing the ordered
pairs and translating the cell sums. In particular, by
\eqref{eq:shellmix}, $\inf_x\theta_x>0$ and $\tau_n\ge\gamma T_n$,
for some $c'>0$ along our subsequence
\[
               \sum_{x\in D_0,\,y\in V} j_n(x,y)\EE D_{xy}\ge c'T_n .
\]
Write $F_n$ for the last two coordinates of $f_n$. For a shell pair
let $u_{xy}=P_n(\pi(y)-\pi(x))/d_n(x,y)$. On $D_{xy}=1$ we have
$(F_n(y)-F_n(x))\cdot u_{xy}=d_n(x,y)>c$. Summing over shell pairs
with $x\in D_0$, we obtain
\begin{align*}
 cc'T_n
 &\le \sum_{x,y} j_n(x,y) u_{xy}\cdot
                \EE\big[D_{xy}(F_n(y)-F_n(x))\big]\\
 &=\sum_{x,y} j_n(x,y) u_{xy}\cdot
                \EE\big[I_x F_n(y)-I_y F_n(x)\big]+o(T_n)=o(T_n).
\end{align*}
The replacement uses \eqref{eq:shellreplace} in both orders and
boundedness of $F_n$. The last equality follows from the cancellation
in \eqref{eq:shellmix}. This contradiction proves the lemma.
\end{proof}

\subsection{The choice of ellipse}

Write $T_2(s)=\nu\{z:|z|>s\}$ for the Euclidean tail. We have
$T_2(\sqrt2s)\le T(s)$. Under the hypothesis of
Proposition~\ref{prop:short} it follows that $\liminf_{s\to\infty}sT_2(s)=0$.
We first choose a nearly minimal
ellipse subject to two constraints, one on the omitted mass and one
on its smaller semiaxis. The latter will allow us to handle thin
ellipses by a finite collection of paths.

\begin{lemma}\label{lem:shellshape}
Suppose $\liminf_{s\to\infty}sT_2(s)=0$ and fix $W>0$. There are
arbitrarily small $t>0$ and invertible $P$ with $\|P\|\le1/W$
such that the following holds for every $Q\in\mathcal Q$. Put
$F=\{z:|QPz|\le1\}$ and $c=1/200$. Then $\nu(F\setcomp)\le t$ and
\[
                \frac1{\|QP\|}<\frac Wc
                  \quad\text{or}\quad
                \nu\big((cF)\setcomp\big)>2t .
\]
\end{lemma}

\begin{proof}
Let $A(t)$ be the infimum of the areas of closed centred ellipses
$E$ containing the closed disc of radius $W$ about zero with
$\nu(E\setcomp)\le t$. This infimum is finite for $t>0$ by considering
large discs, and at least $\pi W^2$. There are arbitrarily small
$t>0$ with
\begin{equation}\label{eq:shellarea}
                             A(t)\le27 A(3t).
\end{equation}
Otherwise, starting at sufficiently small $t_0>0$ and iterating
along $t_0 3^{-j}$ gives $A(t_0 3^{-j})\ge27^j A(t_0)$. By
monotonicity $A(t)\ge C t^{-3}$ for all sufficiently small $t$,
with $C>0$. But at arbitrarily large $s$ we have $T_2(s)\le1/s$,
giving $A(1/s)\le\pi s^2$, a contradiction.

Choose $t$ as in \eqref{eq:shellarea} and an admissible
$E=\{z:|Pz|\le1\}$ of area at most $2A(t)$. Then $\|P\|\le1/W$.
For every $Q\in\mathcal Q$ we have $E\subset F$, giving the first
bound. If both alternatives fail, $E\cap cF$ contains the disc of
radius $W$ and misses mass at most $3t$. In $P$-coordinates this
intersection lies in the unit disc and in the strip $|v\cdot z|\le c$
for a unit eigenvector $v$ of $Q$ of eigenvalue one. Hence it lies
in the ellipse of semiaxes $\sqrt2 c$ and $\sqrt2$ along $v$ and
its perpendicular. Pulling this ellipse back by $P$ gives an
admissible ellipse for $A(3t)$ of area $2c$ times that of $E$. Thus
\[
                 A(3t)\le4cA(t)\le108cA(3t),
\]
which is impossible.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:short}]
We may take $0<\delta<1$. Choose $m$ so that $S_m$ misses the unique
infinite cluster with probability less than $\delta/8$. Now fix
$0<a<1$. For each integer $W\ge1$ choose an integer
$K>\sqrt2(W/(ca)+m)$, with $c$ as in Lemma~\ref{lem:shellshape}.
With probability at least $1-3\delta/8$, the seed and its two
translates by $K e_1,K e_2$ all meet the infinite cluster. In
particular there are open paths from $S_m$ to each of the two
translates. By exhaustion, in some fixed finite window both connections
occur with probability greater than $1-\delta/2$. For any unit vector
$u$, at least one of the translated seeds lies wholly in
$\{x:|u\cdot\pi(x)|>W/(ca)\}$, since $\max_i|u\cdot e_i|\ge1/\sqrt2$.

Choose $t$ in Lemma~\ref{lem:shellshape} smaller than every positive
bond probability in this window. A displacement set omitting mass at
most $t$ retains every positive bond of the window, since translating
its first endpoint into $D_0$ gives a contribution to $\nu$ of at
least its probability at that displacement. With the corresponding
$P=P_W$ put $B=aP$. Thus $\|B\|\le a/W$. For any $Q\in\mathcal Q$
the displacements retained in $G(QB,a)$ are those in $F$, and we
seek a path to $\{x:|QP\pi(x)|\ge1/a\}$.

If $1/\|QP\|<W/c$, take a unit right singular vector $u$ for the
largest singular value of $QP$. Then $|QP z|\ge\|QP\|\,|u\cdot z|$.
The paths in the fixed window therefore give the desired exit with
probability greater than $1-\delta/2$.

Otherwise $\nu((cF)\setcomp)>2t$ and $\nu(F\setcomp)\le t$, so the
shell $F\setminus cF$ accounts for more than half the mass outside
$cF$. If the required bound failed for arbitrarily large $W$, choose
one offending $Q$ for each such $W$ along a sequence tending to infinity.
Apply Lemma~\ref{lem:shell} with maps $QP_W$ of norm at most $1/W$,
$\gamma=1/2$ and $L=2/a$. By a union bound over the fixed $S_m$,
with probability at least $1-\delta/8-o(1)$ some vertex of $S_m$ in
the infinite cluster has a retained cluster of transformed diameter
greater than $2/a$. This cluster cannot lie inside the disc of radius
$1/a$ in those coordinates. We obtain a contradiction, proving the
uniform exit bound for all sufficiently large $W$.
\end{proof}
\section{Proof of the finite size criterion}\label{sec:end}

\begin{proof}[Proof of Proposition~\ref{prop:cell}]
If the conclusion fails, there is a sequence of cell laws with the
same \(d_0,b_*,l_*,p_0\), vertices \(x_j\), integers \(n_j\to\infty\)
and a constant \(q>0\) such that
\begin{equation}\label{eq:contra}
                 \PP_j(n_j\le |C_{x_j}|<\infty)\ge q .
\end{equation}
By translation and passage to a subsequence take \(x_j=x\in D_0\).
Let \(T_j\) be the displacement tail of the \(j\)-th law. Passing to
a further subsequence, assume that \(T_j(s)\to t(s)\in[0,\infty]\)
for every positive integer \(s\). Then \(t\) is nonincreasing.
Put \(\eta=q/3\). We claim that along a subsequence, for one fixed
\(m\) and all sufficiently large \(j\),
\begin{equation}\label{eq:highhit}
              \PP_j(S_m\text{ meets an infinite cluster})\ge 1-\eta .
\end{equation}
Indeed, this suffices for a contradiction. Concatenating skeleton
paths of length at most \(l_*\) between neighbouring cells gives
\(S_m\subseteq B_s^G(x)\) for a fixed \(s\) throughout the sequence.
By Lemma~\ref{lem:near} and~\eqref{eq:highhit},
\(q\le\eta+C_s n_j^{-1/2}\), contrary to \(\eta<q\).

\emph{Case 1. \(\inf_s t(s)>0\).}
Take \(\lambda=\lambda(\eta)\) from Proposition~\ref{prop:escape}.
For any union of finitely many whole cells, the expected fraction
of vertices in clusters of size at least \(n_j\) is the same as
in \(D_0\), hence at least \(q/d_0\) by~\eqref{eq:contra}.
Apply Lemma~\ref{lem:amplify} to the exhaustion by \(S_i\). On a
subsequence, a fixed finite set meets a cluster of size at least
\(N_j\) with probability at least \(1-\lambda\), where \(N_j\to\infty\).
Proposition~\ref{prop:escape} gives~\eqref{eq:highhit}.

\emph{Case 2. \(\inf_s t(s)=0\).}
Then \(\sup_j T_j(s)\to0\) as \(s\to\infty\). Indeed, first choose
\(s\) with sufficiently small limit and then increase it to handle
the finitely many exceptional indices, using summability.
By diagonal extraction let the probabilities and skeletons converge
pointwise, and for each translation let a choice of lifts and their
inverses converge pointwise too. This is possible since the cells are
finite. The limits are inverse bijections preserving the limiting
probabilities \(p\) and skeleton. Every skeleton path of length at
most \(l_*\) from a fixed vertex stays within a fixed finite set by
the displacement bound. Thus the distance bound between neighbouring
cells persists, as does the lower bound \(p_0\). Each row converges in
\(\ell^1\) by pointwise convergence on finite sets and the uniform
tail bound, which also holds for \(p\) by Fatou's lemma.

Couple the laws by common independent uniform variables, one per bond.
For any finite \(W\ni x\), the probability of a disagreement with
the limit on a bond incident to \(W\) is at most the sum over \(W\)
of the row differences in \(\ell^1\), hence tends to zero. On agreement,
if the limiting cluster of \(x\) lies in \(W\), it coincides with
the approximating cluster. Since eventually \(n_j>|W|\),
\eqref{eq:contra} gives \(\PP_p(C_x\not\subseteq W)\ge q\).
Exhausting \(V\) by such sets yields \(\PP_p(|C_x|=\infty)\ge q\).

Take \(\delta=\delta_0(\eta)\) from Proposition~\ref{prop:exit}.
According as \(\liminf_{s\to\infty}sT(s)\) for the limit is positive
or zero, Proposition~\ref{prop:long} or~\ref{prop:short} gives one
\(m\) for this \(\delta\). Now choose \(0<a<\min(1,a_*)\) for this
\(m\), then \(B\) small enough for Proposition~\ref{prop:exit} and
satisfying~\eqref{eq:exit}. By pointwise convergence the last part
of Proposition~\ref{prop:exit} gives~\eqref{eq:highhit} for all
sufficiently large \(j\).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:criterion}]
Proposition~\ref{prop:fast} settles the case of unbounded
\(|B_r^H(o)|/r^2\). Otherwise use Lemma~\ref{lem:cells} for the fixed
host, action and skeleton. The cell data are common to all the laws
in the theorem and to all their restrictions at cutoffs \(R\ge R_G\).
Thus Proposition~\ref{prop:cell} gives~\eqref{eq:uniformtail},
which implies~\eqref{eq:criterion} as shown in Section~\ref{sec:intro}.
\end{proof}
\appendix
\section{A comparison with deterministic paths}\label{sec:demin}

For completeness we give a proof of the single-source bond case of
Demin's comparison~\cite[Theorem~1.4]{demin}. We follow his Sections~2--3,
specialising the argument to ordinary edges throughout.

\begin{lemma}\label{lem:path}
Let a finite graph carry independent bonds with probabilities in
\([0,1]\). Fix a vertex \(o\) and sets \(A,T\) with
\(\PP(o\leftrightarrow A)>0\). Suppose that for each deterministic
simple path \(\gamma\) from \(o\) stopped at its first visit to \(A\),
\(\PP(\gamma\not\leftrightarrow T)\le\eta\), where \(0<\eta<1\).
Here we test the vertex set of the path in the original product
law. Include paths using bonds of probability zero and the trivial
path when \(o\in A\). Then
\[
 \PP(o\not\leftrightarrow T\mid o\leftrightarrow A)
       \le \frac{4}{4+\log(1/\eta)} .
\]
\end{lemma}

\begin{proof}
Discard loops. First suppose all probabilities lie in \((0,1)\).

\emph{Separated terminals.}
In an auxiliary finite graph let \(B\) be a set of terminals,
\(W\) the remaining vertices and \(M,T\subseteq W\).
On the event \(\mathcal D\) that no two terminals are connected,
each open component \(C\) in \(W\) is adjacent by open bonds to at
most one terminal, its \emph{label}. Bonds between terminals can
be discarded since they are closed on \(\mathcal D\) and do not
affect first contact with \(B\).
Let \(n_i\) count the components meeting \(M\) with label \(i\).
Weight the product law by \(\ind_{\mathcal D}w(n)\) and normalise
to obtain \(\PP_w\), where for each unit coordinate vector \(e_i\)
\[
                 0<w(n)/2\le w(n+e_i)\le w(n).
\]
For \(T\subseteq R\subseteq W\) write
\(F_R=\{R\not\leftrightarrow B\}\). We claim that
\begin{equation}\label{eq:pathodds}
  \frac{\PP_w(F_T\setcomp)}{\PP_w(F_T)}
        \ge V/4,\qquad V=-\log\PP(F_T).
\end{equation}

Write \(E(C,i)\) for all bonds from \(C\) to \(i\), and set
\[
 g(C)=\sum_{i\in B}\left(\prod_{e\in E(C,i)}(1-p_e)^{-1}-1\right),
 \quad G=\sum_{C:C\cap T\ne\varnothing}g(C),\quad
 Y_R=\EE_w[G\mid F_R].
\]
Each summand in \(g\) is the sum over nonempty subsets of \(E(C,i)\)
of the products of opening odds \(p_e/(1-p_e)\). In particular
\(g\) is superadditive on disjoint sets.

We prove \(V\le 2Y_R\) by induction on the number of bonds within
\(W\). If none touches \(T\), use \(-\log(1-p)\le p/(1-p)\) on
each bond from \(T\) to \(B\). Otherwise choose a bond \(ty\) within
\(W\) with \(t\in T\), of probability \(p\). Use subscripts 0 and 1
for deletion and contraction, taking images of the sets under
contraction, keeping parallel bonds and discarding loops.
Write \(Y_i=Y_{i,R}\) for the corresponding expectations and put
\(Y_*=Y_{0,R\cup\{y\}}\). Let \(\lambda\) be the odds of
\(y\leftrightarrow B\) under \(\PP_{0,w}\) given \(F_R\).

Opening \(ty\) preserves \(\mathcal D\cap F_R\) precisely when
\(y\) misses \(B\) in deletion. In that case only unlabelled
components can merge, so the weight is unchanged. The conditional
opening probability under \(\PP_w\) given \(F_R\) is therefore
\(q=p/(1+(1-p)\lambda)\), and
\[
 e^{-V}=(1-p)e^{-V_0}+pe^{-V_1},\qquad
 Y_R=(1-q)Y_0+qY_1.
\]

We have \(Y_1\ge Y_*+\lambda\). Indeed, under \(\PP_{0,w}\)
given \(F_{R\cup\{y\}}\), identifying \(t,y\) gives the weighted
contraction law given \(F_R\). By superadditivity \(G\) does not
decrease. It gains at least \(g(C_y)\) if the component \(C_y\)
of \(y\) within \(W\) misses \(R\), since that component was
previously uncounted. To see that the expected gain is at least
\(\lambda\), take a configuration contributing to the numerator
of these odds and close all open bonds from \(C_y\) to terminals.
Then \(C_y\) misses \(R\) and the configuration contributes to the
denominator. Summing over the ways of restoring those bonds costs
at most \(g(C_y)\) times the weight of the cleared configuration,
since adding a label cannot increase \(w\).

Put \(b=\max(Y_1-Y_0,\lambda)\). By induction
\(V_0\le2\min(Y_0,Y_*)\le2(Y_1-b)\) and \(V_1\le2Y_1\). Hence
\[
 V\le2(Y_1-b)+\int_0^b\frac{2p\,ds}{p+(1-p)e^{2s}}
 \le 2(Y_1-b)+\frac{2pb}{1+(1-p)b}\le2Y_R .
\]
The integral equals \(-\log(1-p+pe^{-2b})\). Its denominator
is at least \((1+(1-p)s)^2\) by the quadratic Taylor bound, and
\(p/(1+(1-p)b)\le q\).

On \(\mathcal D\cap F_T\), open any one subset counted by \(G\).
Separation persists, and the factor \(w\) decreases by at most
a factor of two. The image determines the original configuration
and the subset, since we need only close the open terminal bonds
of components meeting \(T\). Summing the resulting weights gives
odds at least \(Y_T/2\), proving~\eqref{eq:pathodds}.

\smallskip\noindent\emph{Selecting an endpoint.}
Return to the given graph. We may merge parallel bonds since this
preserves connections and the vertex sets of paths. On
\(\{o\leftrightarrow A\}\) form the incidence tree of the vertices
and blocks of the open cluster of \(o\), rooted at \(o\). The blocks
are bridges and maximal two-connected subgraphs. Recall that two
blocks share at most one vertex and a cycle of incident blocks
would merge them into one. This gives the tree property, with all
vertices included, even those belonging to only one block.

At each node choose uniformly among children whose subtrees contain
a vertex of \(A\), including the child itself. At a vertex in \(A\)
include the option of stopping there. Denote the selected endpoint
by \(a\). Fix a possible \(a\) and the union \(F\) of the blocks
traversed on the tree path from \(o\) to \(a\), with vertex set
\(B\) including \(o\) even if \(a=o\).

For this endpoint the prescribed union occurs precisely when all
edges of \(F\) are open and in the remaining graph, with those edges
deleted, the vertices of \(B\) are pairwise separated. Indeed an
additional open path between distinct vertices of \(B\), internally
outside \(B\), would form a cycle with a path in \(F\), enlarging
or merging traversed blocks. Conversely, attachments at individual
vertices leave these blocks unchanged.

In the remaining graph take \(M=A\setminus B\). The probability
of selecting \(a\) is the product \(w(n)\) of the reciprocals of
the numbers of choices along the tree path. At a vertex \(i\) on
the path this number is
\(\ind_{\{i\ne a\}}+\ind_{\{i\in A\}}+n_i\), since the branches
attached there correspond to components after removing \(i\).
At a traversed block the number is one plus the number of its
vertices \(i\) off the tree path with \(i\in A\) or \(n_i>0\).
Each such vertex belongs to just one traversed block. Increasing
one \(n_i\) by one therefore increases at most one count by at most
one. This gives the required bounds on \(w\).

Conditional on the chosen endpoint and union, the remaining bonds
thus have law \(\PP_w\). If \(B\) meets \(T\), the connection is
certain. Otherwise failure is exactly \(F_T\). A fixed simple
path in \(F\) from \(o\) to \(a\), truncated at its first visit
to \(A\), lies in \(B\). Since paths from \(T\) can be stopped at
first contact with \(B\), deleting the edges of \(F\) does not
alter the product probability of \(F_T\). Thus \(\PP(F_T)\le\eta\)
and~\eqref{eq:pathodds} gives the claimed bound. Average over the
choices. Finally approximate deterministic probabilities by interior
ones, using continuity of all finite connection probabilities and
of the maximum over the finitely many path tests. The bound extends
continuously to zero miss probability.
\end{proof}
\printbibliography
\end{document}